\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.12in,vmargin=1.04in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Absolute Profinite Rigidity of Lattices in PSL(2,C)},pdfauthor={Sayed Barez},
 pdfsubject={Finite quotients of hyperbolic three-manifold groups},
 pdfkeywords={profinite rigidity, lattices, fibered manifolds, free groups, surface groups}}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}

\newcommand{\ZZ}{\widehat{\mathbb Z}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\cP}{\mathcal P}

\newcommand{\PSL}{\mathrm{PSL}_2(\C)}
\newcommand{\eps}{\varepsilon}

\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\GL}{\operatorname{GL}}

\title{\LARGE Absolute Profinite Rigidity of Lattices in $\PSL$}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $\Gamma$ be a finitely generated group with a finite-index subgroup isomorphic to a lattice in $\mathrm{PSL}_2(\mathbb C)$. We prove that any finitely generated residually finite group with the same finite quotients as $\Gamma$ is isomorphic to $\Gamma$. The argument treats both cocompact and nonuniform lattices. Its main step recovers the discrete kernel of an integral character when the closure of that kernel is the profinite completion of a nonabelian free group of finite rank or of a closed orientable surface group of genus at least two. We compare two Laurent expansions of a crossed homomorphism and use their difference to construct a tree with prescribed vertex stabilizers. In the nonuniform case, simultaneous filling and doubling recover the boundary classes of the fiber.
\end{abstract}

\section{Introduction}

For a group $G$ let $\mathcal C(G)$ denote the set of isomorphism classes of its finite quotients.
A finitely generated residually finite group is \emph{absolutely profinitely rigid} if its class
in the collection of finitely generated residually finite groups is determined by $\mathcal C(G)$.
There is no marking of the quotients and no prescribed correspondence between the quotient maps.

\begin{mainthm}\label{thm:main}
Let $\Gamma$ be a finitely generated group with a finite-index subgroup isomorphic to a lattice
in $\PSL$. If $E$ is finitely
generated and residually finite, then
\[
              \mathcal C(E)=\mathcal C(\Gamma)
                    \quad\Longrightarrow\quad E\cong\Gamma .
\]
\end{mainthm}

For lattices this gives the complex case of Bridson's conjecture
\cite[Conjecture~18.2.1]{Bridson} and answers Reid's question
\cite[Question~4.3]{Reid}.
It includes all orientable finite-volume hyperbolic three-manifolds, closed or cusped, and allows
torsion in the lattice. Bridson, McReynolds, Reid and Spitler \cite{BMRS} established absolute
rigidity for individual arithmetic examples, including the Weeks manifold group. Liu \cite{Liu}
proved a finiteness theorem within finite-volume hyperbolic three-manifolds. Xu's preprint
\cite[Theorem~1.2 and Corollary~1.8]{Xu} establishes rigidity among lattices and gives the
conclusion of Theorem~\ref{thm:main} when $E$ is already known to be virtually a three-manifold group.

The task is therefore to recognize a three-manifold group inside $E$.
We allow presentations of $E$ with infinitely many relations on finitely many generators.
In particular, the kernel of a homomorphism $E\to\Z$ need not come with any finite generating set.

\begin{mainthm}[Discrete kernels]\label{thm:kernel}
Let $A$ be finitely generated and residually finite, let $u:A\twoheadrightarrow\Z$, and set
$M=\ker u$. Let $S$ be either a free group of finite rank at least two or the fundamental group of
a closed orientable surface of genus at least two. If
\[
             \ker(\widehat u:\widehat A\to\ZZ)\cong\widehat S,
\]
then $M\cong S$ and the natural map $\widehat M\to\overline M$ is an isomorphism.
\end{mainthm}

Here $\overline M$ denotes closure in $\widehat A$. The equality with the completed kernel follows by taking
finite quotients of $A/M$. The topology induced on $M$ is initially unknown. In particular,
identifying $\overline M$ does not by itself identify the full profinite completion of the
discrete group $M$.

\subsection{Outline and inputs}
In Section~\ref{sec:characters} we pass to matched finite-index subgroups and transport a fibered
character up to multiplication by a profinite unit. We use a finite-field test for nonfibered
characters and the geometry of the dual Thurston polytope. For a cusped manifold we construct the
required finite cover by tracking stable loops through a relatively hyperbolic filling.

To prove Theorem~\ref{thm:kernel}, Section~\ref{sec:solvable} takes the image $G$ of $M$ in its prosolvable
completion. Let $r$ denote the first Betti number of $S$. We use the constants
\[
\begin{array}{c|ccc}
 S&\delta&q&f\\ \hline
 F_r&0&r-1&r\\
 \pi_1(\Sigma_g),\quad r=2g&1&r-2&r-1
\end{array}
\qquad q=r-1-\delta,\quad f=q+1 .
\]
The same two integers $q$ and $\delta$ control both the rank of a module over a Laurent polynomial
ring and the contribution of its torsion to ordinary homology. We prove finite generation of $G$
by constructing an action on a tree from two expansions of an augmentation-ideal basis. The
surface case then uses the cohomological recognition theorem of Jaikin-Zapirain and Morales
\cite[Theorem~B(2)]{JM}. For the free case we use the finite-coefficient detection theorem in
Goel's preprint \cite[Theorem~B]{GoelF}. The epimorphism $\widehat S\to\widehat G$ is obtained
only after we have proved finite generation.

A free-by-cyclic group need not come with a geometric monodromy. In Section~\ref{sec:peripheral} we identify the periodic
maximal cyclic subgroups, fill their powers and double along them. This uses the free-group recognition theorem \cite[Theorem~A]{GoelF},
the surface criterion \cite[Theorem~B(1)]{JM} and the relative hyperbolicity
criterion of Kharlampovich and Miasnikov
\cite[Theorem~11.1]{KM}. Only at the end do we apply Xu's relative theorem to the original groups.

\paragraph{How the finite generation argument fits together.}
The proof of Theorem~\ref{thm:kernel} can be read independently, beginning in
Section~\ref{sec:solvable}. Sections~\ref{sec:tests} and~\ref{sec:level} give finite
generation after passing to the abelianization of each chain term.
Section~\ref{sec:orders} makes finitely many division ring expressions and all their
translates available for specialization at a single level.
Section~\ref{sec:window} uses this to lift finite generation to a crossed product.
Section~\ref{sec:tree} turns the difference of two series into a test for equality
of cosets. Section~\ref{sec:complement} controls the remaining vertex groups by
cyclic-cover homology. Section~\ref{sec:recognition} then identifies the discrete kernel.

\subsection{Passage to matched covers}
For finitely generated groups equality of the sets of finite quotients is equivalent to
isomorphism of profinite completions. Indeed, compactness applied to the finite sets of
epimorphisms onto finite quotients gives a continuous epimorphism in each direction, and finitely
generated profinite groups are Hopfian. For the compactness step any finite collection of quotient
conditions can be satisfied by mapping onto their common refinement. For Hopficity, pulling back
open normal subgroups of a fixed index by a surjection permutes a finite set.

By Selberg's lemma and virtual fibering \cite{Agol,Wise}, take $B\leq\Gamma$ of finite index
isomorphic to the fundamental group of a fibered orientable finite-volume hyperbolic
three-manifold. The group $\Gamma$ is residually finite by linear residual finiteness of $B$ and
passage to finite-index cores. Given an isomorphism $\widehat E\to\widehat\Gamma$, take $A\leq E$
to be the preimage in $E$ of the open subgroup corresponding to $B$. Finite-index subgroups carry
their full profinite topology, so the isomorphism restricts to
\begin{equation}\label{eq:match}
                 \Phi:\widehat A\xrightarrow{\ \sim\ }\widehat B.
\end{equation}
In what follows we use the compact core in the cusped case. A fibered character is a nonzero
integral class on a fibered ray, and is primitive if it maps onto $\Z$.

\section{Matching an integral character}\label{sec:characters}

We use Liu's dual polytope argument \cite[Sections~4--6]{Liu} on only one side of
\eqref{eq:match}. The first lemma allows us to return to that side after specializing twice.
An isomorphism of profinite completions of finitely generated groups identifies the completed free
abelianizations, by taking the maximal abelian quotient and removing the finite torsion subgroup.
Work contravariantly on characters.

\begin{lem}\label{lem:bad}
Fix a finitely generated group \(A\), a finite field \(k\) of characteristic \(p\), and a
representation \(\rho:A\to \GL_d(k)\). For a nonzero integral character \(u\), call it bad for
this representation if
\[
 \dim_{k(t)}Z^1(A,k(t)^d_{\rho t^u}) > d.
\]
The bad rational characters, with zero adjoined and denominators cleared, form a finite union of
rational linear subspaces. If $\widehat B\to\widehat A$ is an isomorphism with $B$ finitely
generated, the pullback of a bad character stays bad after every additive specialization of its
values to $\Q$, for the pulled-back representation.
\end{lem}
\begin{proof}
The coboundaries have dimension exactly \(d\), by considering a group element of nonzero height.
The values on a finite generating tuple determine a crossed homomorphism. The only constraints are
the linear equations on those values obtained by evaluation on the relators. Even for an
presentation with infinitely many relators there are only finitely many columns. If there are
\(l\) generators, badness therefore says that all minors of order \((l-1)d\) vanish. Before
substituting \(u\), those minors are Laurent polynomials on the free abelianization. Their ideal
has a finite generating subset by Noetherianity. Each polynomial vanishes identically after
substitution exactly when its terms can be partitioned into blocks of zero coefficient sum with
equal exponent values in each block. Taking the finite intersections over the generating minors
proves the first assertion. Scaling by any nonzero integer has no effect.

Suppose \(\widehat B\to\widehat A\) is an isomorphism with \(B\) finitely generated. Pull back
\(u\) to \(v:B\to\widehat{\mathbb Z}\) and pull back \(\rho\) using its continuous extension. If
\(u\) is bad, then \emph{every} additive map from the subgroup generated by the values of \(v\) to
\(\mathbb Q\) makes \(v\) a bad rational character, with zero included by convention.

Indeed fix any root of unity \(z\in\overline k^\times\), and work over the finite field
\(k'=k(z)\). Substitute
\[
 a\longmapsto z^a(1+T)^{a_p},\qquad a\in\widehat{\mathbb Z},
\]
where \(a_p\) is its \(p\)-component, and use the usual power series defined by truncation modulo
powers of \(T\). Over \(k'[[T]]/(T^n)\) the twisted actions extend continuously, and the
dimensions over \(k'\) of the crossed homomorphism spaces on the two groups are identical. This
follows by interpreting cocycles as lifts into a finite semidirect product. Dividing those
dimensions by \(n\) and taking the limit gives the nullities over \(k'((T))\). Indeed the row span
over the power series DVR is finitely generated and Smith form gives an error bounded
independently of \(n\). On \(A\) the nullity is unchanged by \(t\mapsto z(1+T)\), an embedding of
the rational function field. Thus all the required minors on \(B\) vanish after every such
substitution.

These substitutions jointly separate the elements of the group algebra \(k[\widehat{\mathbb Z}]\)
of the abstract additive group. Given a finite support, choose a prime-to-\(p\) modulus separating
the distinct prime-to-\(p\) parts, and a power \(p^a\) separating the distinct \(p\)-parts. Reduce
modulo \(T^{p^a}\). The powers \((1+T)^j\) for \(0\le j<p^a\) are a basis. Orthogonality of all
characters of the prime-to-\(p\) cyclic group then separates every coefficient. Consequently the
minors vanish already in the abstract group algebra and remain zero after any stated
specialization. Rescale rational values into the integers. This proves the assertion.

\end{proof}

\subsection{An interior vertex in a cover}
For a fibered cone $C$ let $D(C)$ be the projectivization of its nonzero dual cone in real first
homology. Equivalently one takes the slice on which a fixed class in $C$ has value one. The
Thurston norm is a norm on our compact cores, so this slice is compact and of full projective
dimension.

\begin{lem}\label{lem:tracking}
For a fibered cone $C$ of such a core $M$ there is a connected finite cover $M'\to M$ with a
vertex of $D(C')$ projecting into the interior of $D(C)$. Here $C'$ contains the pullbacks of
classes in $C$.
\end{lem}
\begin{proof}
For closed $M$ this is \cite[Lemma~6.7]{Liu}. When $b_1(M)=1$ the identity cover suffices. We
treat the cusped case with $b_1(M)>1$.

Write $D=D(C)$ and choose a primitive integral fibered class inside $C$. Use the veering triangulation \(\tau\) of the
manifold obtained by removing all interior singular orbits of the pseudo-Anosov suspension, with
its stable track. By Landry \cite[Section~4.3, Lemma~4.5 and Theorem~4.7]{Land} every oriented
stable loop belongs homologically to the dual cone, and minimal stable loops generate it. The
triangulation and track lift to finite covers. In fact the suspension in a cover is the lifted
flow up to scaling the time parameter to account for divisibility of the pulled-back class, the
removed singular orbits are precisely the lifts, and the rectangle construction of the ideal
tetrahedra uses the same lifted foliations in the universal cover. Equivalently the same nested
train-track splitting sequence lifts, with the return taken after a power.

The rule for a stable loop is local. Use the finite directed graph of allowed consecutive oriented
branches of the stable track. A state specifies the oriented branch, including which end is
approached, and, if necessary, parity in the alternating small and large condition. At interior
face switches impose the orientation from large to small. Realize each directed transition by the
path from midpoint to midpoint, so the graph maps to \(M\). Its directed closed walks give
precisely these oriented loops, including repetitions. In every cover a minimal stable loop
projects to such a walk, regardless of whether it remains minimal. Its entire fundamental-group
label is retained.

For each facet \(E\) of \(D\), take a primitive integral supporting character \(\psi_E\)
nonnegative on the dual cone and zero on that facet. This character lies on the boundary of \(C\).
On each strongly connected component of the graph give the edges real weights representing the
pullback of \(\psi_E\). There are no negative directed cycles. Subtract a coboundary to make every
edge weight nonnegative by using shortest path distances from a fixed vertex. Every closed walk
representing a class in \(E\) is then carried by a component of the zero-weight subgraph. The
fundamental-group images of the finitely many such components are finitely generated subgroups
\(H_j\) in the kernel of \(\psi_E\).

They all have infinite index, and are geometrically finite. Indeed a geometrically infinite
subgroup of this kind would be a virtual fiber by tameness and the covering theorem. A
finite-index subgroup of the ambient group would then have a fiber subgroup on which \(\psi_E\)
vanishes. Its restriction would be a nonzero multiple of a fiber character. This would give a
finitely generated kernel for \(\psi_E\) itself, contradicting Stallings fibering and the choice
of a cone boundary. Thus the \(H_j\) are relatively quasiconvex with respect to the cusp groups.
See Sun \cite[Section~2]{Sun} for the geometric dichotomy.

\smallskip\noindent\emph{Keeping infinite index in a filling.}

Put \(\Gamma=\pi_1(M)\). Include in the family for the filling step a convex cocompact Schottky
subgroup of rank two, obtained by high powers of two independent loxodromics. For each \(H_j\) let
\(h_j\) be its finite relative height, and select \(h_j+1\) distinct cosets of \(H_j\).

Take a sufficiently long peripherally finite filling simultaneously wide for this finite family.
This is possible by Groves and Manning \cite[Lemma~5.2]{GM}, as every subgroup of a cusp group is
separable in it. The peripheral kernels may also be chosen inside the fixed finite-index subgroups
supplied by Einstein \cite[Theorem~2]{Ein}, since \(\Gamma\) is virtually compact special by Wise
\cite{Wise}. Thus the quotient is hyperbolic and virtually special. The image of the Schottky
subgroup remains free of rank two by \cite[Proposition~4.6]{GM}, since its induced filling has no
peripheral kernel. In particular the quotient is nonelementary.

By \cite[Propositions~4.5 and~4.7 and Theorem~7.15]{GM}, every \(H_j\) has quasiconvex image, the
selected cosets remain distinct by applying 4.7 to their pairwise differences, and relative height
is at most \(h_j\). As all peripheral images are finite, this is ordinary height. An image of
finite index would have height at least \(h_j+1\) because the intersection of all the selected
conjugates would have finite index, hence be infinite. Thus each image has infinite index.

Apply Wise's special quotient theorem to this finite family of infinite-index quasiconvex
subgroups of the nonelementary virtually special hyperbolic quotient, as in the proof of
\cite[Lemma~6.7]{Liu}, using the finite-family form of \cite[Theorem~12.7]{WiseDraft}. We spell
out how to ensure an infinite quotient. In the height reduction argument of \cite[proof of
Lemma~9.4]{Liu2}, choose one infinite member and use the peripheral structure from its malnormal
core. The filling reduces its ordinary height strictly. All the other quasiconvex subgroups are
relatively quasiconvex for this structure. Their induced peripheral subgroups are intersections of
quasiconvex subgroups and are separable in the peripherals by virtual compact specialness. Hence
the fillings may simultaneously be taken wide for those subgroups, and their images remain
quasiconvex with relative heights bounded by the old ordinary heights \cite[Proposition~4.5,
Lemma~5.2 and Theorem~7.15]{GM}. As before, preserve distinct cosets numbering one more than each
old height. For the selected member use also the strict height drop of the malnormal-core filling
\cite[Appendix~A]{Agol}. Take the fillings long enough to preserve nonelementarity, as in
\cite[p.~1216]{Liu2}. The sum of the ordinary heights then decreases and all images retain
infinite index. Iteration terminates. This gives a further nonelementary virtually special
hyperbolic quotient \(Q\) where every \(H_j\) has finite image. Choose a finite-index \(Q'\le Q\)
with positive first Betti number, using the virtual embedding in a right-angled Artin group and
local indicability. Let \(M'\) correspond to its inverse image.

The dual cone upstairs spans all of \(H_1(M';\mathbb R)\) because the Thurston norm is a norm in
this setting, so the fibered cone is pointed. Its generating rays from minimal stable loops cannot
all vanish in \(H_1(Q';\mathbb R)\), since the induced map surjects. Take an extreme ray with
nonzero image and a minimal stable loop on it by Landry. Its projection is nonzero since it
evaluates positively against the chosen fiber character. If its projective image lay in a boundary
facet downstairs, the projected loop would be conjugate into one of the \(H_j\), hence have finite
order in \(Q\). It would therefore have finite order in \(Q'\) and vanish rationally there.
\end{proof}

\subsection{Specializing in both directions}
\begin{prop}\label{prop:unit}
Let $G$ be the fundamental group of a compact core of a connected orientable fibered finite-volume hyperbolic
three-manifold and let $E$ be any finitely generated group. An isomorphism $\widehat E\to\widehat
G$ induces on characters an integral isomorphism multiplied by a unit of $\ZZ$.
\end{prop}
\begin{proof}
Let \(P\) be the matrix on completed character groups (in integral bases) from \(G\) to \(E\), and
\(Q=P^{-1}\) the inverse matrix. Apply arbitrary rational linear functionals to the rational spans
of the entries (inside \(\widehat{\mathbb Z}\otimes\mathbb Q\)), giving matrices \(P_a,Q_b\).
Generic choices are invertible, because the determinant polynomial cannot vanish identically when
the original matrix is invertible. By Lemma~\ref{lem:bad} every invertible composition \(Q_b P_a\) maps each bad union
for \(G\) into itself, using the same representation after the round trip. It preserves that union
exactly. To see this, a linear space over an infinite field cannot be covered by finitely many
proper linear subspaces. The maximal components of largest dimension are therefore permuted, and
the same holds successively in smaller dimensions, since a smaller maximal component cannot map
inside one already permuted.

By the Friedl--Vidussi fibering criterion in the form of \cite[Theorem~4.5]{Liu}, the union over
representations detects all nonfibered rational directions on \(G\). In passing between homology
and cohomology take the dual twisted coefficient system over \(k(t)\), reversing the character
sign, which changes neither the quantification over representations nor the underlying
finite-dimensionality criterion. Hence an invertible rational composition permutes the open
fibered cones. For detail, the nonfibered directions form a finite union of closed rational
polyhedral cones, so are the closure of their rational points. The connected components of the
open complement are the fibered cones.

Select a fibered cone \(C\) and the further finite cover from Lemma~\ref{lem:tracking}, whose
corresponding dual fibered polytope has a vertex projecting to an interior point of the original
dual polytope. Use the entire spans of the matrix entries on both levels together for specializing
each direction. Restriction of characters commutes with every such specialization because
restriction matrices have integer entries. We can choose both specializations so that all four
specialized matrices are invertible, and vary \(a\) in a small open neighborhood with \(b\) fixed.
The resulting compositions permute the fibered cones at both levels, initially for rational
choices and then for real choices by continuity and finiteness. In fact, preservation of the
closed nonfibered set in both directions is closed in the general linear group. In a sufficiently
small connected neighborhood the permutations are constant. Restriction takes the chosen cone into
the upstairs cone by multiplicativity of the Thurston norm under finite covers. The relative
transformations obtained by composing with the inverse of the initial composition therefore fix
the chosen cones at both levels. Their duals fix the vertices of both dual polytopes separately,
by continuity. They also commute with projection, so the dual downstairs fixes the distinguished
interior point. An invertible projective transformation fixing all vertices of a full-dimensional
convex polytope and an interior point individually is the identity. Indeed the homogeneous vertex
vectors are eigenvectors spanning the vector space. If there are several eigenvalues, the cone
splits along the distinct eigenspaces. An interior vector has nonzero projection into each of
these summands since the cone is pointed, contradicting that it is itself an eigenvector.

Thus \(P_a\) varies in a line on this neighborhood and hence everywhere. The dimension of its
linear span is exactly the rational rank of the matrix entries. It follows that the original
character matrix is an integer matrix times a single profinite integer, by taking a generator of
the free rank-one additive span of the entries. Its determinant forces the scalar to be a unit and
the integer matrix unimodular. \end{proof}

\begin{cor}\label{cor:match}
Under \eqref{eq:match}, let $v:B\twoheadrightarrow\Z$ be a primitive fibration and let $S=\ker v$.
There are a primitive character $u:A\to\Z$ and a unit $\lambda\in\ZZ^\times$ with $\widehat
v\Phi=\lambda\widehat u$. Moreover $\Phi$ identifies $\overline{\ker u}$ with $\widehat S$.
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:unit}. The finitely generated group $S$ has cofinally many
characteristic subgroups of finite index. Each corresponding finite quotient extends to a finite
quotient of $B=S\rtimes\Z$ by adjoining the finite cyclic action of the stable letter. Thus $S$
carries its full profinite topology, and its closure is $\ker\widehat v$.
\end{proof}

\section{The topology on a discrete kernel}\label{sec:solvable}

We begin the proof of Theorem~\ref{thm:kernel}. In this section write $A_0$ for the ambient group
$A$ of that theorem. Let $t$ be a lift of $1\in\Z$, so $A_0=M\rtimes\langle t\rangle$, and put
$P=\overline M\cong\widehat S$. Retain the integers $\delta,q,f$ of the introduction. If $V$ is
open in $P$, put $U=M\cap V$. Commutator subgroups of profinite groups in abelianizations are
understood to be closed.

\begin{prop}\label{prop:abelian}
For $b=1+\delta+[P:V]q$ we have
\[
            U^{\ab}\cong\Z^b,\qquad
            \widehat{U^{\ab}}\xrightarrow{\ \sim\ }V^{\ab}.
\]
Every homomorphism from $U$ to a finite solvable group extends uniquely to a continuous homomorphism on $V$.
\end{prop}
\begin{proof}
The automorphism of \(P\) induced by \(t\) permutes finitely many
open subgroups of the given index because \(P\) is topologically finitely generated. Thus \(t^n\)
preserves \(V\) and \(U\) for some \(n>0\). Let \(D_0=U\rtimes\langle t^n\rangle\). Its index in
\(A_0\) is \(n[P:V]\) by density, so \(D_0\) is finitely generated. Hence \(A=U^{\ab}\) is a
finitely generated module over \(R=\mathbb Z[z,z^{-1}]\), where \(z\) acts by conjugation by
\(t^n\). Indeed subtract suitable powers of the stable letter from a finite generating tuple and
use all translates of the resulting elements of \(U\).

The completion of \(A\) in all its finite \emph{module} quotients is canonically \(V^{\ab}\). In
one direction, any such quotient extends as an abelian normal subgroup of a finite quotient of
\(D_0\) by adjoining the finite cyclic action of the stable letter. Finite-index subgroups of
\(A_0\) carry their full profinite topology, so this quotient is induced from the topology on
\(U\) coming from \(V\). Conversely, every finite continuous abelian quotient of \(V\) can be
refined to a finite quotient invariant under the stable letter by intersecting the finite orbit of
its kernel. Since \(U\) is dense in \(V\), the two systems give the asserted identification. The
open subgroup \(V\) is the profinite completion of a subgroup of index \([P:V]\) in \(S\).
Schreier's formula in the free case and multiplicativity of the surface Euler characteristic in
the closed case show that its abelianization is \(\ZZ^{\,b}\), where $b=1+\delta+[P:V]q$.

A finitely generated \(R\)-module is residually finite as a module. In detail, a nonzero element
has proper annihilator contained in a maximal ideal \(\mathfrak m\), and remains nonzero after
localization at \(\mathfrak m\). The Krull intersection theorem in the Noetherian local ring shows
that it survives modulo some power of \(\mathfrak m\). Every maximal residue field is finite by
the finite-type field lemma over \(\mathbb Z\), and \(R/\mathfrak m^k\) is then finite using the
filtration by powers of its finitely generated maximal ideal. Thus \(A\) embeds in its completion,
and in particular has no integer torsion.

For every prime \(p\) and \(a\ge1\) the same argument applied to \(A/p^a A\) embeds it in its
module completion. That completion is the quotient of \(\widehat{\mathbb Z}^{\,b}\) by
\(p^a\widehat{\mathbb Z}^{\,b}\), as the finite module quotients annihilated by \(p^a\) are
precisely the finite quotients of this completed module with that property. Hence \(A/p^a A\) is
finite, and by density it equals \((\mathbb Z/p^a)^b\).

Use a finite presentation matrix over \(R\). Over \(\mathbb Q[z,z^{-1}]\) Smith form gives a
decomposition into free and torsion factors. The same diagonalization and its inverse work over
\(\mathbb Z[1/c][z,z^{-1}]\) for a single positive integer \(c\) after inverting the finitely many
denominators and the nonzero extreme coefficients. Reducing outside that finite set preserves the
free rank and the degrees of the torsion factors. It follows from the finite reductions just
computed that \(A\otimes\mathbb Q\) has dimension \(b\) over \(\mathbb Q\), with no free Laurent
factor.

For each prime \(p\), \(A\) maps densely to the \(p\)-component \(\mathbb Z_p^b\) of the
completion and intertwines \(z\) there with a \(\mathbb Z_p\)-linear automorphism. Its \(\mathbb
Q_p\)-linear extension from \((A\otimes\mathbb Q)\otimes\mathbb Q_p\) is therefore onto and, by
dimension, an isomorphism. The rational characteristic polynomial of \(z\) thus has coefficients
integral at every prime and constant coefficient a unit at every prime. It is monic integral with
constant term \(\pm1\). By Cayley--Hamilton and torsion-freeness it annihilates \(A\) itself.
Every Laurent power reduces to a bounded set of ordinary powers over the integers, proving that
\(A\) is finitely generated free abelian. Now every finite abelian quotient of \(U\) factors
through a quotient \(A/mA\). This proves both claims on abelianizations.

Given a finite solvable image of \(M\), pull back a subnormal series with abelian factors.
Starting at \(M\), the abelianization assertion makes the next kernel open for the topology from
\(P\) at each step, and the subspace topology on it is the one induced by its open closure. Thus
the final kernel is open. A homomorphism to a finite discrete group with open kernel extends
uniquely to the profinite closure by continuity. This same argument applies starting at \(U\).
\end{proof}

\subsection{The residual quotient}
Let $G$ be the image of $M$ in its prosolvable completion $\cP$. Thus $M\to G$ is a quotient by a
characteristic subgroup, and conjugation by $t$ induces an automorphism $\alpha$ of $G$.
Correcting the generators of $A_0$ by powers of $t$ shows that the $\alpha$-translates of a finite
tuple generate $G$. By Proposition~\ref{prop:abelian} the group $\cP$ is the prosolvable
completion of $S$.

\begin{lem}\label{lem:chain}
There is a descending chain
\[
 G=G_0\geq G_1\geq\cdots,\qquad
 \bigcap_i G_i=1,\qquad G_i'\leq G_{i+1},
\]
of characteristic finite-index subgroups with solvable quotients. Every subgroup $H$ open in the
prosolvable topology of $G$ has its full induced prosolvable topology and satisfies
\begin{equation}\label{eq:betti}
             H^{\ab}\cong\Z^{1+\delta+[G:H]q}.
\end{equation}
In particular every nontrivial subgroup of $G$ maps onto $\Z$.
\end{lem}
\begin{proof}
For an open subgroup first take its inverse image $U$ in $M$. Given a finite solvable quotient of
$U$, choose a finite-index normal subgroup $J$ of $M$ inside $U$ with solvable quotient. Intersect
all $M$-conjugates of the kernel of the restricted map on $J$. This is a finite intersection and
the resulting quotient of $J$ embeds into a product of finite solvable groups. The quotient of $M$
is still solvable. Thus the induced topology is full and $\ker(M\to G)$ is invisible to every
finite abelian quotient of $U$. Since $U^{\ab}$ is free abelian of finite rank, $U^{\ab}\to
H^{\ab}$ is an isomorphism. This proves \eqref{eq:betti}. The same argument for $S$ identifies the
prosolvable completion of $H$ with that of the corresponding finite-index subgroup of $S$. It
applies also to all cyclic covers of $H$.

Intersect the kernels of all maps to finite solvable groups of bounded order, increasing the
bound. These characteristic subgroups have finite index because $\cP$ is topologically finitely
generated. Refine every consecutive pair by the inverse images of the derived series of the
intervening finite solvable quotient. These are characteristic and give the required chain. For a
nontrivial subgroup take the last $G_i$ containing it. Its image in $G_i^{\ab}$ is nonzero, giving
the final assertion. In particular $G$ is torsion-free.
\end{proof}

\begin{lem}\label{lem:characteristiczero}
For $H$ as above let $V$ be a complex finite-dimensional representation of $H$ with finite
solvable image and no fixed vectors. Then
\[
                 \dim_\C Z^1(H,V)=(1+[G:H]q)\dim_\C V.
\]
\end{lem}
\begin{proof}
Let $J$ be the kernel and $\Delta=H/J$. The corresponding subgroup of $S$ has the same finite
quotient with the same action on the profinite abelianization of the kernel. This follows by
taking the open kernel in the shared prosolvable completion and using the preceding core argument.
Both integral abelianizations are free of finite rank. Their rational $\Delta$-characters agree,
since they agree over $\Q_p$ for every prime $p$.

Finite-index Shapiro identifies $H^1(H,\C[\Delta])$ with $\Hom(J,\C)$, equivariantly for the other
regular action. For the corresponding covering of a rose or closed oriented surface the cellular
Euler characteristic gives $\delta+1$ copies of the trivial representation and $[G:H]q$ copies of
the regular representation in first cohomology. Indeed $H^0$ is trivial of dimension one and in
the closed case the deck transformations preserve orientation on $H^2$. The coboundaries
contribute the regular module modulo one trivial summand. Taking direct summands of the regular
representation now gives the formula, since $V$ has no trivial summand. Equivalently, restriction
and averaging identify $H^1(H,V)$ with $\Hom_{\Delta}(J^{\ab}\otimes\C,V)$. This calculation does
not require finite generation of $J$.
\end{proof}

\section{Finite tests for a semilinear presentation}\label{sec:tests}

We will apply the same recurrence argument first to commutative Laurent coefficients and later to
a division ring. The finite quotients used to detect the ranks must preserve the inverses at
\emph{every} translate of a coefficient.

\begin{lem}\label{lem:avoid}
Let \(A\) be finite-rank free abelian of positive rank, \(a\) an automorphism, and
\(f_1,\ldots,f_s\in\mathbb Q[A]\) nonzero. There is a nontrivial finite-order complex character
\(\lambda\) such that
\[
               \lambda(a^j f_i)\ne0\qquad(j\in\mathbb Z,\ 1\le i\le s).
\]
\end{lem}
\begin{proof}
For each nonzero difference \(v\) of exponents within a polynomial, choose a separate prime
\(q_v\) larger than the maximum support size, avoiding all primes at which \(v\) reduces to zero,
such that the characteristic polynomial of \(a\) splits modulo \(q_v\). There are infinitely many
choices by the completely split case of Chebotarev. Include an extra nonzero vector on the list to
ensure a nontrivial character. On the cyclic subspace generated by the reductions of \(a^j v\),
take a nonzero eigenfunctional for the dual action. It cannot vanish on \(v\) since the orbit
spans. Extend the functional arbitrarily outside that subspace, and use it to give a character of
order \(q_v\). The product of these characters separates all pairs of distinct exponents within
any given polynomial, simultaneously under every translate.

For completeness, rational linear independence of the resulting values within a support follows
from the prime sizes. For a squarefree product of primes, any collection of fewer than the
smallest prime many distinct roots of unity of that order is linearly independent over \(\mathbb
Q\). Induct by singling out one prime \(q\), grouping by powers of a primitive \(q\)-th root and
using that its minimal polynomial over the remaining cyclotomic field is the cyclotomic polynomial
of degree \(q-1\), by multiplicativity of Euler's function. At least one coefficient group is
empty, so all are zero, and the induction applies within each group. This proves the claim.

The character has finite orbit under $a$ because it has finite order and $A$ has finite rank. For
an integral list one can also obtain a finite-field specialization avoiding the whole orbit.
Reduce the cyclotomic integer values modulo a prime ideal avoiding their finitely many nonzero
values. By keeping one extra nontrivial character value distinct from one the reduced character
may be chosen nontrivial as well.
\end{proof}

\subsection{Skew Laurent matrices}
Let $D$ be a division ring with automorphism $\alpha$ and write $\Lambda=D[z,z^{-1};\alpha]$,
where $zd=\alpha(d)z$. Free left modules are written as rows. Encode translates of $l$ symbols by
the $z^i$ multiples of their basis rows. A relation is a finite row and its shift applies $\alpha$
to every coefficient while raising the site index by one.

\begin{lem}\label{lem:recurrence}
Let $U$ be the quotient of $\Lambda^l$ by the left span of a possibly infinite family of rows.
Finitely many rows and a finite calculation over $D$ determine the following data.
\begin{enumerate}
\item Either $\dim_D U$ is infinite, or it is the sum of the widths of the nonzero diagonal
entries in a diagonalization with no missing column.
\item The same conclusion holds after a matrix specialization of the coefficients preserving that
finite calculation and its translates, with dimension multiplied by the size of the matrices. It
suffices that the specialization be defined on a subring containing the original row coefficients,
the finite data and all their translates. It need not intertwine $\alpha$ with a field
automorphism on the target.
\end{enumerate}
Here a matrix specialization of size $b$ over $k$ replaces the $l$ symbols at each site by $bl$
scalar symbols. At site $i$ an entry $d z^j$ has coefficient the matrix image of $\alpha^i(d)$ and
ends at site $i+j$.
\end{lem}
\begin{proof}
The width is the largest exponent minus the smallest. After shifting the lowest power to zero,
polynomial division on either side gives a Euclidean algorithm for width. In particular $\Lambda$
is left Noetherian, so a finite subfamily generates the relation module. For its matrix choose a
nonzero entry of least width. Use left and right division to clear its column and row, restarting
on a smaller nonzero remainder. Continue on the remaining block. No divisibility assertion about
consecutive diagonal entries is needed.

Retain the coefficients in the row and column operations and their inverses, the diagonal entries
and the inverses of their two extreme coefficients. Normalize every nonzero diagonal to start at
zero. Every additional original row, after the column operations, vanishes in the missing columns
and is a left multiple of the corresponding diagonal in each occupied column. To recover each
multiple, first shift the dividend into nonnegative degrees. Its multiplier must then have
nonnegative degrees by the nonzero constant term. Left polynomial division uses only the retained
inverses and translates. The zero remainder identities therefore survive under the same
specialization, including for an infinite starting list.

At the level of the underlying module over $D$, skew multiplication is exactly composition of the
site operations just described. The specialized operations and their inverses remain inverse
finite-band operations. A missing column leaves arbitrary symbols at every site. A diagonal of
width $w$ leaves precisely $w$ consecutive sites free. The two invertible extremes give the
recurrences in either direction. A nonzero finite combination of shifted relations cannot be
supported in fewer than $w+1$ consecutive sites, by looking at its two extremes. This also proves
the claim for matrix coefficients, counting $b$ scalar symbols per site.

Dually, the equations on the values of a crossed homomorphism allow arbitrary initial values on
those $w$ sites, or arbitrary sequences in a missing column. The recurrence works in either
interpretation, on finitely supported formal generators or on unrestricted sequences of values.
\end{proof}

\section{Generation at a fixed abelian level}\label{sec:level}

For a group $H$ write $I_{\Z}(H)$ and $I_H$ for its integral and rational left augmentation
ideals, respectively. Put $e_x=x-1$. The rule $e_{xy}=e_x+x e_y$ presents the augmentation ideal
on symbols $e_x$ for all group elements. In particular maps from it to a left module are crossed
homomorphisms. For a smaller generating family one uses the equations obtained by expanding the
relators by this rule.

\begin{prop}\label{prop:level}
For every chain term $H=G_i$ let $A=H^{\ab}$ and $R=\Z[A]$. Then
\[
          M_H=R\otimes_{\Z[H]} I_{\Z}(H)
\]
is finitely generated and torsion-free over $R$, of rank $\rk A-\delta$. Consequently $H/H''$ is
finitely generated and
$\Q[A]\otimes_{\Q[H]} I_G$ is finitely generated over $\Q[A]$.
\end{prop}
\begin{proof}
Put $b=\rk A$ and $m=b-\delta$. The group $H\rtimes_\alpha\Z$ has finite index in
$G\rtimes_\alpha\Z$, so $H$ is generated by the $\alpha$-translates of a finite tuple. Hence
$M=M_H$ is finitely generated over $\Lambda_R=R[z,z^{-1};\alpha]$, with $z$ acting by $\alpha$. This ring
is left Noetherian by the skew Hilbert basis theorem. In particular we have a finite presentation
over $\Lambda_R$.

\smallskip\noindent\emph{Completions at closed points.}
Fix a maximal ideal $\mathfrak m$ of $R$, put $O=\widehat{R_{\mathfrak m}}$ and $R_n=R/\mathfrak
m^n$. Every $R_n$ is finite. For a finite $R_n$-module $V$, the functor $\Hom_R(M,V)$ is the
crossed homomorphism functor of $H$ with coefficients in $V$. Its action has finite abelian image.
The semidirect product defining a lift of that action is finite solvable. All lifts extend to the
prosolvable completion and hence correspond naturally to crossed homomorphisms of the finite-index subgroup of $S$ corresponding to $H$.

Use the standard presentation of the comparison group with $b$ generators. In the free case the
functor is $V\mapsto V^b$. In the surface case its values are the solutions in $V^b$ of one
equation with coefficients
\[
          (1-u_2,u_1-1,\ldots,1-u_b,u_{b-1}-1).
\]
Indeed the relator is a product of commutators acting trivially, and the $u_j$ are the images in
$R_n^\times$ of the standard generators under the transported abelian action. These images are
compatible in $n$ by using the maps on $R_n$ itself.

The vector space $M/\mathfrak m M$ is finite-dimensional by the description of its dual over the
residue field. Lifting a finite spanning list generates $M/\mathfrak m^n M$ because $\mathfrak m
R_n$ is nilpotent. Thus both representing modules are finite, and the natural identifications give
compatible isomorphisms of $M/\mathfrak m^n M$ with the corresponding presented modules. Passing
to inverse limits gives
\[
    M^\wedge=\varprojlim_n M/\mathfrak m^n M\cong
       \begin{cases} O^b & \delta=0,\\ O^b/Ov & \delta=1,\end{cases}
\]
where $v$ is the indicated vector over $O$. The presentation passes to the limit by completeness
of finite modules over the complete Noetherian ring $O$.

In the surface case the entries of $v$ generate the augmentation ideal extended to $O$. Modulo
each $\mathfrak m^n$ the transported generators generate the image of $A$ in the finite unit group
by density. The ideals therefore agree at every finite level and hence in $O$ by closedness. This
ideal either equals $O$ or contains a regular sequence of length two, obtained by subtracting one
from two independent basis variables of $A$ and using flatness. The ring $O$ is a domain since it
is a regular local ring. If $\lambda\in\Frac O$ and $\lambda v\in O^b$, then $\lambda$ multiplies
the ideal into $O$. For a regular sequence $x,y$ in the ideal, reduce $y(x\lambda)=x(y\lambda)$
modulo $x$ to obtain $x\lambda\in xO$. Thus $\lambda\in O$, also immediate in the unit ideal case.
It follows that $M^\wedge$ is torsion-free of rank $m$ in both cases.

\smallskip\noindent\emph{The generic rank.}
Pass to $F=\Frac R$ and diagonalize the finite skew presentation by Lemma~\ref{lem:recurrence}.
Apply Lemma~\ref{lem:avoid} on $A$ to the nonzero denominators of the finite calculation,
including the endpoint inverses. Evaluation at the resulting nontrivial complex torsion character
is defined on the ring generated by $R$ and all translates of these fractions. The specialized
presentation is the one for $\C\otimes_R M$, with this character giving the scalar action. Its
dual is $Z^1(H,\C_\lambda)$, of dimension $m=1+[G:H]q$ by Lemma~\ref{lem:characteristiczero}. Thus
$F\otimes_R M$ also has dimension $m$.

\smallskip\noindent\emph{A common denominator.}
Let $U$ be the $R$-torsion of $M$ and write $W=M/U\subset F^m$, choosing an $F$-basis from $W$. The map
\[
                    M\otimes_R O\longrightarrow M^\wedge
\]
is surjective by lifting generators modulo $\mathfrak m$ and using Nakayama's lemma on the finite
target. The map kills $U\otimes_R O$ and is generically an isomorphism by equality of ranks. The
module $W\otimes_R O$ embeds in $(F\otimes_R O)^m$ by flatness, so it is torsion-free over $O$.
Hence $W\otimes_R O\cong M^\wedge$. Faithful flatness over $R_{\mathfrak m}$ shows that
$W_{\mathfrak m}$ is finite over $R_{\mathfrak m}$. Indeed one need only take the finitely many
elements of $W$ involved in expressions for generators after extension and test the cokernel.

We justify the passage to one global denominator. Write the two semilinear operations $z^{\pm1}$
on $F^m$ as matrices followed by the corresponding scalar automorphisms. Take the irreducible
factors of the denominators of these matrices and of a finite list of $\Lambda_R$-generators of $W$. Every
denominator prime occurring in $W$ belongs to an $\alpha$-orbit of this finite list. For each
listed prime choose a maximal ideal containing it. Such an ideal has finite orbit under $\alpha$,
since its residue field is finite and $R$ has only finitely many homomorphisms to that field. Thus
every possible denominator prime lies under one of finitely many maximal ideals. A common
denominator at one such maximal ideal bounds the denominator valuation at every prime below it.
Their product clears all denominators in $W$, since $R$ is a unique factorization domain.
Noetherianity now gives finite generation of $W$ over $R$.

\smallskip\noindent\emph{Torsion.}
The module $U$ is a $\Lambda_R$-submodule and thus finitely generated over $\Lambda_R$. If nonzero it admits a
simple quotient $U/V$. By Roseblade's theorem in the form of Ershov and He
\cite[Theorem~2.1(a)]{EH}, this quotient is finite, because $\Lambda_R$ is the integral group ring of the
polycyclic group $A\rtimes\Z$. Hence $M/V$ is finite over $R$. A nonzero element of $U/V$ survives
modulo $\mathfrak m^n(M/V)$ for some maximal ideal and some $n$, by localization and Krull
intersection. Its lift in $U$ maps to zero in every $M^\wedge$, a contradiction. This proves $M=W$.

Finally the augmentation sequence embeds
$\Tor_1^{\Z[H]}(R,\Z)\cong H_1(H',\Z)=H'/H''$
in $M$, by Shapiro. This submodule is finite over $R$. Lift its module generators and generators
of $A$ to generate $H/H''$. Restriction to $H$ gives
\[
       I_{\Z}(G)\cong I_{\Z}(H)\oplus\Z[H]^{[G:H]-1}
\]
by using the differences from one of the nonidentity coset representatives. Extension of scalars
gives the remaining assertion.
\end{proof}

\section{Ordered expansions on a countable chain}\label{sec:orders}

Here we establish the specialization needed for the noncommutative calculation. It is important
that $G$ may still be infinitely generated. We give the argument on the chain of
Lemma~\ref{lem:chain}, using the division rings and expansion method of Kielak
\cite[Sections~2--4]{Kielak}. We use successively refined orders to keep track of a single level
that works for an entire orbit.

\subsection{Division rings and orders}
Write $C_i=G_i'$, $A_i=G_i/C_i$. For any subgroup $H\leq G$ let $D(H)$ be the division closure of
$\Q[H]$ in the ring of operators affiliated to the group von Neumann algebra of $H$. Each finitely
generated subgroup is residually finite rationally solvable (RFRS) by restriction of the chain. In
fact the restriction of $G_i\to A_i$ kills the kernel of rational abelianization of the
intersected subgroup. The strong Atiyah theorem for RFRS groups and Linnell's division ring
criterion apply as in \cite[Sections~2 and~4]{Kielak}. These division rings are compatible under
inclusion by the coset decomposition of the regular representation. Their directed union over the
finitely generated subgroups of $H$ is a division ring generated by $\Q[H]$ as a division ring, so
equals $D(H)$.

For $K\trianglelefteq H$ with quotient finite or finite-rank free abelian, coset lifts are
independent over $D(K)$. An alleged finite dependence can be tested in the finitely generated
subgroup containing the lifts and all letters used to express the coefficients, with kernel its
intersection with $K$. Apply \cite[Lemma~2.22 and Proposition~2.23]{Kielak}. Thus the crossed
product $D(K)*(H/K)$ embeds in $D(H)$. For a finite quotient it is already a division ring by
finite dimension. For a finite-rank free abelian quotient it is an Ore domain with division ring
of fractions $D(H)$. We use normalized sections of the quotient maps. In this notation the star
includes the conjugation action and the factor set given by the section.

Choose injective additive maps $\theta_i:A_i\to\R$ and also write $\theta_i$ for their pullbacks
to $G_i$. Order $A_i$ lexicographically by
\[
                v_i=(\theta_0,\ldots,\theta_i)|_{G_i}.
\]
The kernel of $v_i$ is $C_i$. Each later order retains the earlier coordinates first. For $x\in
D(G_k)$ and $j\geq k$ write $M_{j,k}(x)$ for the matrix of right multiplication by $x$ on rows of
left $D(G_j)$-coordinates, using representatives of $G_j\backslash G_k$. This is a ring
homomorphism. Expand each entry as a Malcev--Neumann series on the ordered group $A_j$ with
coefficients in $D(C_j)$.

Call the matrix \emph{integral at level $j$} when all its series coefficients lie in the ordinary
group ring $\Q[C_j]$ for every choice of the indicated orders. Integrality here concerns finite
group support, with rational scalar coefficients allowed. Changing representatives only permutes
coordinates and multiplies on the left and right by group elements.

\begin{prop}\label{prop:orders}
For every $x\in D(G_k)$, the matrices $M_{j,k}(x)$ are integral for all sufficiently large $j$.
For a finite list, one threshold works for all its translates under all powers of a
chain-preserving automorphism.
\end{prop}

\subsection{Support and restriction}
We record the series facts used in the proof.

\begin{lem}\label{lem:series}
For a fixed nonzero entry in $D(G_i)$ the possible leading terms, including their coefficients,
form a finite set as the orders vary. For each order the support lies in the sum of the leading
exponent and a monoid generated by finitely many strictly positive elements of $A_i$.
\end{lem}
\begin{proof}
Write the entry as a fraction of two finite sums over $A_i$ with coefficients in $D(C_i)$. Remove
their leading terms and expand the inverse by a geometric series. The coefficient twists preserve
the exponents of products. The leading terms are determined by the two finite choices. A monoid
generated by a finite list of positive vectors in an ordered abelian group is well ordered and
each of its elements has only finitely many representations by words in that list. Indeed,
Dickson's lemma on multiplicity vectors rules out an infinite strict descent or infinitely many
different multiplicities giving the same element. Each multiplicity vector gives only finitely
many words.
\end{proof}

\begin{lem}\label{lem:restrict}
Integrality persists upon restriction from $G_i$ to $G_{i+1}$. More generally, let $0\ne y\in
D(G_k)$ and $j\geq k$. Each exponent in the entry $(a,b)$ of $M_{j,k}(y)$ has first $k+1$
coordinates at least
\begin{equation}\label{eq:offset}
                  v_k(a)+\ord_{v_k}(y)-v_k(b)
\end{equation}
in lexicographic order, where $\ord$ is the leading valuation.
\end{lem}
\begin{proof}
Put $H=G_i$ and $U=G_{i+1}$. Since $C_i\leq U$, expansion over $H/C_i$ separates the cosets of $U$
simply by partitioning exponents modulo $U/C_i$. In fact $D(U)$ is supported over $U/C_i$ in this
expansion, as follows by taking fractions. For a matrix row indexed by $a$, multiply first by $a$
on the left. In column $b$ keep the corresponding coset and remove $b$ on the right.

The order on $U/C_{i+1}$ first compares the projection to $U/C_i$, then orders $C_i/C_{i+1}$ by
the last character. One may regroup the series as series on $U/C_i$ with coefficients that are
series on $C_i/C_{i+1}$ over $D(C_{i+1})$. A subset is well ordered in lexicographic order exactly
when its projection and all its fibers are well ordered. Multiplication respects this regrouping,
since every fixed exponent receives only finitely many contributions and conjugation by $U$ acts
trivially on $C_i/C_{i+1}$. Expanding the coarse coefficients in the finer field gives the refined
expansion, as the maps agree on the group ring and hence on its fractions. A coefficient in
$\Q[C_i]$ expands finitely with coefficients in $\Q[C_{i+1}]$. This proves persistence. It also
proves \eqref{eq:offset} at one step before any integrality assertion. On iteration the
intermediate offsets cancel, proving the bound for all $j$.
\end{proof}

\subsection{Inverting matrices after restriction}
Fix $H=G_k$. Call $x\in D(H)$ eventually integral if it has the conclusion of
Proposition~\ref{prop:orders} for this $k$. Such elements form a ring by the series multiplication
rule. For $x\in D(G_i)$ with $i\geq k$, the restriction from $H$ has diagonal blocks corresponding
to $axa^{-1}$ for representatives $a$ of $G_i\backslash H$. Thus eventual integrality relative to
$H$ is equivalent to that of these finitely many conjugates relative to $G_i$, always retaining
the earlier ordering coordinates.

\begin{lem}\label{lem:invert}
Suppose $x\ne0$ is eventually integral in $D(H)$. Suppose a finite set of nonzero $b\in D(H)$ have
eventually integral inverses, and for every order at level $k$ at least one satisfies
\[
                       \ord_{v_k}(xb^{-1}-1)>0,
\]
where zero has valuation $+\infty$. Then $x^{-1}$ is eventually integral.
\end{lem}
\begin{proof}
Choose $j$ large enough for $x$ and all $b^{-1}$. For the given order take $y=xb^{-1}-1$ and
suppose $y\ne0$. Shift the weight of every exponent in the entry $(a,c)$ of $M_{j,k}(y)$ by
$-v_k(a)+v_k(c)$, padding this vector by zeros. By Lemma~\ref{lem:restrict} and \eqref{eq:offset} every adjusted weight is
strictly positive. By Lemma~\ref{lem:series} each nonempty adjusted support is contained in a
translate of a finitely generated positive monoid by a strictly positive vector. Use the union of
the finite lists of translates and generators for the entire matrix.

Along a matrix multiplication path the adjusted weights add, since the intermediate offsets
cancel. Fixed endpoints and a fixed exponent give a fixed adjusted weight. The word bound of
Lemma~\ref{lem:series} bounds both path length and choices of exponents, with only finitely many
paths for each allowed length. The series
\[
                  \sum_{n\geq0}(-M_{j,k}(y))^n
\]
therefore has well-ordered supports and finite contributions to every coefficient. Its
coefficients belong to $\Q[C_j]$. By formal multiplication it is the unique inverse of
$1+M_{j,k}(y)$, so is the expansion of the matrix of $(1+y)^{-1}$. Now use
$x^{-1}=b^{-1}(1+y)^{-1}$. The level was chosen independently of the order.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:orders}]
First invert nonzero group-ring elements, by induction on support size simultaneously at all
starting levels. One term is immediate. If the support meets several classes in $A_k$, each
possible leading term $b$ is the part on one class and has smaller support. Apply
Lemma~\ref{lem:invert}. Otherwise take the last level $i\geq k$ at which the support lies in one
coset of $G_i$. This exists by residuality when the support has size at least two. Translate the
element into $\Q[G_i]$. Its support now meets several classes of $A_i$ since $C_i\leq G_{i+1}$.
The same holds for every $H$-conjugate by normality. Apply the preceding argument at $i$ and
return using the diagonal blocks.

Next invert an arbitrary nonzero eventually integral $x$, by induction on $i-k$ where $i$ is a
level of integrality. For $i=k$ the finitely many possible leading terms belong to $\Q[H]$. The
first induction and Lemma~\ref{lem:invert} apply. Otherwise decompose $x$ into its nonzero
$G_{k+1}$-coset parts. At level $i$ the matrix of one part retains the corresponding blocks of the
original matrix and sets the others to zero, because distinct coarse cosets give disjoint column
blocks in each row. After removing its representative on the right, each part lies in $D(G_{k+1})$
and all its conjugate diagonal blocks are integral at $i$. Apply induction with starting level
$k+1$ to these conjugates and return by diagonal blocks. Thus every nonzero part has eventually
integral inverse. Different parts have disjoint sets of $v_k$-values because $C_k\leq G_{k+1}$.
The part of least valuation supplies $b$ in Lemma~\ref{lem:invert}.

The eventually integral elements form a division ring containing the group ring, proving the
assertion. Transporting the orders and representatives by an automorphism preserving the chain
shows that the same levels work for all translates.
\end{proof}

\subsection{Specializing rational expressions}
Write $\Q(A_i)=\Frac\Q[A_i]$. The finite crossed product
\[
          \mathcal R_i=\Q(A_i)*(G/G_i)
\]
uses the group extension $G/C_i$ of $G/G_i$ by $A_i$. It acts on rows over $\Q(A_i)$ by right
multiplication.

\begin{prop}\label{prop:specialize}
For a finite list of rational expressions defined in $D(G)$, all sufficiently late levels admit a
homomorphism to $\mathcal R_i$ from the ring generated by $\Q[G]$, the specified expressions,
their subexpressions and all their $\alpha$-translates. It extends the map induced by $G\to G/C_i$
and respects the shifts. There is also a nonzero finite-dimensional complex representation of $G$
with finite solvable image and no invariants on which all these expressions and their translates
are defined and all their ring identities hold.
\end{prop}
\begin{proof}
Apply Proposition~\ref{prop:orders} to the list with all subexpressions. At a common level apply
the augmentation on $\Q[C_i]$ coefficientwise to the matrix expansions. This gives a ring map to
matrices over the commutative ordered series field on $A_i$, since augmentation respects
conjugations and sends all section twists to one. The initial group-ring matrices become Laurent
polynomial matrices. Every specified inverse is still a matrix inverse. Ordinary matrix inversion
thus puts the entries in $\Q(A_i)$ independently of the order. Inversion stays in the finite
crossed product, since injective right multiplication on this finite-dimensional left
$\Q(A_i)$-space is surjective. The construction agrees with rational evaluation and commutes with
$\alpha$. Any identity involves only finitely many translates and holds at the same level.

Put $H=G_i$. The determinant numerators and denominators required for the original list are
nonzero Laurent polynomials on \(H^{\ab}\). When we change the coset representatives by \(\alpha^j\),
each translated list is the corresponding transform of the original one under \(\alpha^j\) on
\(H^{\ab}\). Returning to the original coset representatives conjugates by a monomial permutation
matrix, introducing no further poles. Apply Lemma~\ref{lem:avoid} to the finitely many initial
polynomials and induce the resulting character from \(H\) to \(G\). The image is finite
solvable because the normal subgroup \(H\) acts through finitely many finite-order characters and
the quotient is finite solvable. The induced representation has no invariant vectors since the
original character is nontrivial. The rational identities survive specialization because every
expression appearing in any particular identity is defined there. This proves the assertion.
\end{proof}

\begin{prop}\label{prop:dimension}
Let $D=D(G)$. The left $D$-space $D\otimes_{\Q[G]} I_G$ has dimension $f=q+1$. Choose a basis
$e_x$, $x\in X$, from group elements, and write $d_a$ for the row of coordinates of $e_a$ in this
basis. All entries of all $d_a$ belong to the ring generated by $\Q[G]$ and the
$\alpha$-translates of a single finite list of rational expressions. The basis may include a
letter nonzero in $G^{\ab}$.
\end{prop}
\begin{proof}
Take generators indexed by translates of the finite tuple for $G$ and use all relators, expanded
by the crossed homomorphism rule. This presents the augmentation ideal, since imposing all
relators gives exactly the universal module for crossed homomorphisms. After tensoring with $D$
the relation rows and all their shifts form the skew presentation of Lemma~\ref{lem:recurrence}.
Include every coefficient and inverse in its finite calculation in
Proposition~\ref{prop:specialize}. On the resulting representation $V$ the full system of
equations gives $Z^1(G,V)$ of dimension $f\dim_\C V$ by Lemma~\ref{lem:characteristiczero}. Thus
no column is missing and the sum of the widths is $f$.

The surviving consecutive symbols of the diagonal presentation form a $D$-basis. The two
recurrences express symbols at every site by using only the operations retained in the lemma and
their translates. Change to a basis chosen among the $e_x$, adding the finitely many
change-of-basis entries to the list. The identity $e_{ab}=e_a+a e_b$ treats arbitrary words. The
multiplication map to $D$ sends $e_x$ to $x-1$, so any letter detected by $G^{\ab}$ gives a
nonzero vector.
\end{proof}

\section{Finite generation over a crossed product}\label{sec:window}

We need a finite spanning set before choosing an ordinary integral height. The expansion statement
for translates in Proposition~\ref{prop:orders} does not provide a single ordinary height working
for an infinite list. The following result keeps all the abelian variables until a finite list is
available.

\begin{prop}\label{prop:cross}
Fix a chain term $L=G_k$ and write $N=L'$, $A=L/N$ and $R=D(N)*A\subset D(L)$. Then
\[
                     M=R\otimes_{\Q[L]} I_G
\]
is a finitely generated left $R$-module.
\end{prop}

\subsection{Coefficient rings at deeper levels}
For $i\geq k$ we have $C_i\leq N$. Inside $\Q(A_i)*(L/G_i)$ set
\[
 E_i=\Q((N\cap G_i)/C_i)*(N/(N\cap G_i)),\qquad R_i=E_i*A ,
\]
where $\Q(B)$ denotes the fraction field of the group ring of the free abelian group $B$. In $R_i$
use the image of the chosen section of $L\to A$. Conjugation preserves $E_i$ because $N$ and $G_i$
are normal in $L$. These really are direct sums over the stated groups. Values in different
$L/(NG_i)$ cosets occupy disjoint blocks of $G_i$-cosets. Within a single block, distinct values
of $A$ yield distinct cosets of $(N\cap G_i)/C_i$ in $A_i$, hence linearly independent monomials
over the smaller fraction field after clearing denominators.

For a finite list of expressions in $D(N)$ with all subexpressions taken in that division ring,
Proposition~\ref{prop:specialize} gives values in $E_i$ at every sufficiently deep level. For
inverses, an element of $E_i$ invertible in the ambient crossed product has injective right
multiplication on $E_i$. This is a linear map on a finite-dimensional left space over $\Q((N\cap
G_i)/C_i)$, hence is onto. The assertion follows recursively. We can simultaneously use all
$\alpha$-translates and all $L$-conjugates, since conjugation uses group elements and introduces
no additional denominators. The maps on the specified coefficient subrings extend to the
corresponding crossed products with $A$ and commute with $\alpha$. We call these partial
specializations \emph{projections} below. No homomorphism out of the whole division ring is asserted.

\subsection{Preserving elimination}
\begin{lem}\label{lem:eliminate}
Given finitely many rows of $R^b$, one can retain finitely many coefficient expressions so that
every sufficiently deep projection has both of the following properties.
\begin{enumerate}
 \item Intersection of the row span with a prescribed coordinate block is generated by the
projections of any fixed finite generating list of the original intersection.
 \item The rows span the entire module after projection if and only if they did before projection.
\end{enumerate}
The data may be chosen for finitely many such tests and all their translates.
\end{lem}
\begin{proof}
Identify $A$ with $\Z^a$. Use the twisted monoid algebra on $\N_0^{2a}$ over $D(N)$ with
multiplication pulled back along $(u,v)\mapsto u-v$. Write $X^w$ for its monomials. The
coefficient automorphisms and factor set are those of $R$ pulled back along this map. The kernel
of the natural map to $R$ is generated as a left ideal by $X^{(e_j,e_j)}-1$ for $1\leq j\leq a$.
Indeed opposite variable pairs can be canceled without a twist because the section is normalized
at zero. The remaining monomials correspond bijectively to $A$. The same description holds over
$E_i$. Lift the rows and add the kernel generators in every position.

Use a position order putting the unwanted block first in priority, and degree lexicographic order
within positions. This is a well-order compatible with adding a common exponent. The leading
exponents of a submodule over $D(N)$ are upward closed at each position. Dickson's lemma gives
finitely many minimal exponents. Choose monic rows realizing these and use left multiples to
reduce the leading term, which strictly decreases at each step. This also proves left
Noetherianity in finite free modules and their quotients.

For each pair of these rows leading in the same position, translate the exponents to their
componentwise maximum, normalizing both leading coefficients to one, and reduce the difference to
zero. There are finitely many tests. They suffice even over $E_i$, where nonzero coefficients need
not be invertible. To see this, take an expression of an element as a sum of monomial multiples of
the monic rows with least possible largest leading term. If the contributions at that term cancel,
write their sum as a sum of left coefficient multiples of differences of normalized translates, by
subtracting a single reference translate. Each difference is a normalized translate of the tested
difference at the componentwise maximum, by associativity and uniqueness of normalization. The
reductions replace the top contributions by strictly lower ones. This contradicts minimality. Only
the monic leading coefficients and the unit twists were inverted.

Keep these reductions and the finite expressions of the monic rows in the original list and
conversely. Projection preserves the leading terms and all the certificates just given. Reducing
an element supported in the retained block now uses only rows with no unwanted positions. Include
the mutual expressions with the chosen intersection generators. If the original span is proper, a
monomial not divisible by any leading term survives in the quotient and stays outside the
projected span. This proves both conclusions after imposing the kernel rows. For translates use
the transported order and section, or transport the complete specialized calculation by $\alpha$.
\end{proof}

\subsection{Bounded intervals of relations}
\begin{proof}[Proof of Proposition~\ref{prop:cross}]
Present $I_G$ over $\Q[L]$ using all translates of finitely many symbols and all actual relations.
As initial symbols take the $e_x$ of an orbit generating tuple multiplied on the left by
representatives for $L\backslash G$. This suffices since each translate of a transversal is
another transversal. After extension to $R$ we have $b$ symbols at each integer site. The shift
applies $\alpha$ to coefficients.

For $n\geq0$ let $H_n$ be the module of all relations supported on $[0,n]$ after extension, and
let $D_n\subset R^b$ be its image at zero. The $H_n$ are finite over $R$ by the Noetherianity
proved above. The increasing chain $D_n$ stabilizes, say at $m\geq1$. For $0\leq n\leq m$ choose
generators of $H_n$, including lifts of generators of $D_n$. Include finite expressions for each
chosen row in terms of actual relations. Such expressions exist by right exactness of extension of
scalars.

We verify that the translates of the chosen list for $H_m$ present
\[
                    M_i=R_i\otimes_{\Q[L]} I_G
\]
at all sufficiently deep levels. For each $D_n$, $0\leq n\leq m$, retain the monic reduction data
in Lemma~\ref{lem:eliminate}, with expressions in the generators for which lifts have been chosen.
Include also expressions of the shorter lists in $H_m$. All of this is finite. Shift any actual
relation to start at site zero, with last site $n$. Its first coefficient row lies in
$D_{\min(n,m)}$. Reduce it using that fixed monic calculation. Subtract the corresponding lifted
relations, without introducing a position above $n$. Shift the remaining interval and repeat.

In this reduction there is no division by a new coefficient. One multiplies the current leading
coefficient by a fixed monic reducer with a unit monomial twist. The initial coefficients were in
$\Q[L]$. Addition, products, conjugations and shifts keep every subsequent calculation in the
subring on which the chosen projection is defined. The reduction therefore projects for
\emph{each} actual relation at the same level $i$. Conversely, the chosen rows project to
relations by the saved expressions in actual relations. This proves the presentation assertion,
and the same reduction before projection proves it for $M$.

Put $V=R^{b(m+1)}/H_m$ and $U=R^{bm}/H_{m-1}$. The first and last $m$ sites of $V$ give injections
of $U$ and its one-step twist, since all relations on either block have been included. Apply
Lemma~\ref{lem:eliminate} to the two intersections and to the cokernels obtained by adjoining the
corresponding coordinate rows to $H_m$. Over $R_i$ both overlap maps are still injective, and
surjectivity of each is preserved in both directions.

The full projected presentation is obtained by gluing copies of $V_i$ along consecutive copies of
$U_i$, with the appropriate shift on coefficients. Indeed gluing identifies exactly the common
symbols and imposes the relations in each interval. For injections of $P$ into $B$ and $C$, both
$B$ and $C$ inject into $(B\oplus C)/\{(p,-p):p\in P\}$, and the quotient by $B$ is $C/P$.
Induction shows that finite chains embed into larger chains and into $M_i$. If either overlap map
were not surjective, extending at the corresponding end would add a nonzero quotient at every
step. No finite list could generate $M_i$, since every finite list is supported on a finite chain.

On the other hand $M_i$ is a quotient of
\[
        R_i\otimes_{\Q[A_i]}
          \big(\Q[A_i]\otimes_{\Q[G_i]} I_G\big)
\]
by the additional balancing relations for $L$. This is finitely generated by
Proposition~\ref{prop:level}. Hence both overlap maps are onto. They are then onto before
projection, and the same gluing argument shows that $V$ alone generates $M$.
\end{proof}

\section{Opposite Laurent expansions and a tree}\label{sec:tree}

Choose the basis from Proposition~\ref{prop:dimension}, including an element $x_0$ with nonzero
abelianization. Write $F=\langle X\rangle$. The coordinate rows satisfy
\begin{equation}\label{eq:fox}
        d_{ab}=d_a+a d_b,\qquad
        d_a(x-1)_{x\in X}^{\rm col}=a-1 .
\end{equation}
The second identity is multiplication into $D(G)$. The group $F$ is freely generated by $X$.
Indeed, a shortest nonempty reduced relator traces a simple cycle in the Cayley graph with these
generators. Its row computed by \eqref{eq:fox} is the signed edge chain in the $X$-coordinates,
since $d_x$ is a basis row. No oriented edge can cancel with the reverse except by backtracking or
repeating a vertex, contradicting reducedness or minimality. A loop of length one also gives a
nonzero row.

\begin{prop}\label{prop:height}
There are a chain term $L$, a primitive character $\chi:L\to\Z$, a height-one element $s$ and
$N=\ker\chi$ with the following properties. Write $w_a$ for the long row of left
$D(L)$-coordinates of $d_a$ on representatives of $L\backslash G$.
\begin{enumerate}
 \item The two Laurent expansions of every entry of every $w_a$ in $s$ have coefficients in $\Q[N]$.
 \item All $w_a$ lie in the left span of a finite list of rows over $P=D(N)[s,s^{-1}]$, with
multiplication twisted by conjugation.
 \item For every $a\in G$ the restriction of $\chi$ to $L\cap aFa^{-1}$ is nonzero.
\end{enumerate}
\end{prop}
\begin{proof}
Choose $L=G_i$ sufficiently deep for the expressions in Proposition~\ref{prop:dimension}, using
Proposition~\ref{prop:orders}. For the order $v_i$ and its opposite, all entries of all $w_a$ have
coefficients in $\Q[L']$, since the coordinates are read from the row of the identity
representative in the multiplication matrices. Set $A=L/L'$ and $R=D(L')*A$.

The $L$-linear map $I_G\to D(L)^{f[G:L]}$ defined by $e_a\mapsto w_a$ extends to an $R$-linear map
on $R\otimes_{\Q[L]} I_G$. By Proposition~\ref{prop:cross} the image is generated by finitely many
actual rows $w_a$. Apply Lemma~\ref{lem:series} to their entries for both orders. Collect the
positive monoid generators for the first order and the negatives of those for the opposite order.
Some real character is strictly positive on the entire finite list. Indeed, on this list the
lexicographic signs agree with the signs of
\[
    (\theta_0+\eps\theta_1+\cdots+\eps^i\theta_i)|_L
\]
for all sufficiently small positive $\eps$. This defines a nonempty open set of characters
satisfying the required inequalities.

Only finitely many $L$-conjugacy classes of the subgroups in (3) occur. For each representative
$a$, a positive power of $ax_0a^{-1}$ lies in $L$ and is detected by a character restricted from
$G$. Hence the forbidden hyperplanes are proper. Choose a rational character in the open set
avoiding them, and scale it to a primitive integral $\chi$. Put $N=\ker\chi$ and choose $s$
mapping to one.

Each $R$-linear combination of the finite list has support in finitely many translates of the
chosen monoids for the respective orders, as elements of $R$ have finite $A$-support. In
particular there are finitely many exponents below each $\chi$-bound for the first expansion, and
above each bound for the second. For the actual rows $w_a$ we already know that all coefficients
lie in $\Q[L']$, regardless of the coefficients used in a spanning expression. Regroup by
$\chi$-height to obtain finite coefficients in $\Q[N]$. The resulting series are the ordinary
Laurent expansions over $D(N)$ at the two ends. Indeed clear a right Ore denominator in $R$,
regroup the finite product identity by height, and use uniqueness of the inverse in each Laurent
series field. Finally $R\subset P$ because $L'\leq N$. This proves all three statements.
\end{proof}

\subsection{Separating cosets}
Write $J(w)$ for the difference of the Laurent expansions of a row over $D(L)$ at zero and at
infinity. Use coefficients on the left of $s^j$ and regard the result as a two-sided sequence.
Such sequences form a left $P$-module by finite convolution. The map $J$ is additive and
$P$-linear. Set $J_a=J(w_a)$.

\begin{lem}\label{lem:separate}
There is a finite projection to coordinates and heights $J_a\mapsto j_a\in\Q[N]^b$ such that
\begin{align}
                 j_{na}&=j_n+n j_a &&(n\in N,\ a\in G),\label{eq:cocycle}\\
                 j_a=j_c&\ \Longleftrightarrow\ aF=cF &&(a,c\in G).\label{eq:detect}
\end{align}
\end{lem}
\begin{proof}
For each row $v$ in the finite list of Proposition~\ref{prop:height}, clear a common nonzero left
denominator $p\in P$. Then $pJ(v)=0$. Both endpoint coefficients of $p$ are invertible over
$D(N)$. Applying $s^i$ to this identity for all $i\in\Z$ and solving at either end gives
\[
       \dim_{D(N)}\operatorname{span}_{D(N)}
                       \{s^i J(v):i\in\Z\}\leq\operatorname{width}(p).
\]
The coefficients after translation are conjugated but remain invertible. Summing over the finite
list bounds the dimension of the left span of all $J_a$. On this finite-dimensional space some
finite collection of coordinate evaluations is injective. While their common kernel is nonzero,
choose a nonvanishing coordinate of one vector in it to reduce its dimension.

The projected rows have coefficients in $\Q[N]$. Multiplication by height-zero elements commutes
with extracting the chosen coordinates, giving \eqref{eq:cocycle} from \eqref{eq:fox}. Equality
$j_a=j_c$ forces $J_a=J_c$. The two expansions of $w_a-w_c$ thus agree, and the common sequence is
bounded in both directions in height. Its coefficients are in $\Q[N]$, so $d_a-d_c\in\Q[G]^f$. By
\eqref{eq:fox}, $a-c$ belongs to the left ideal generated by $x-1$ for $x\in X$. Passing to the
permutation module $\Q[G/F]$ gives $aF=cF$. Conversely $d_{ah}-d_a=a d_h$ is a group-ring row for
$h\in F$, by expansion of a word on $X$. Its two expansions agree.
\end{proof}

\begin{prop}\label{prop:tree}
There is an $N$-tree with trivial edge stabilizers containing vertices indexed equivariantly and
injectively by $G/F$. For each $K\leq N$ the groups $K\cap aFa^{-1}$ for representatives of
$K\backslash G/F$ occur simultaneously as free factors of $K$, allowing individual conjugations in $K$.
\end{prop}
\begin{proof}
Use the affine action $n\cdot u=j_n+nu$ on $\Q[N]^b$. To apply the Dicks--Dunwoody Almost
Stability Theorem \cite{Dicks}, identify these rows with finitely supported functions on the free
$N$-set $N\times\{1,\ldots,b\}$. Define a function $\eta$ on this set by taking $\eta(h,i)$ to be
the coefficient of $1$ in component $i$ of $j_{h^{-1}}$. Under ordinary left translation,
\eqref{eq:cocycle} gives
\[
                        n\eta-\eta=j_n.
\]
Thus the affine action is isomorphic to the action on the invariant class of all functions
differing from $\eta$ at finitely many points, with trivial action on the value set $\Q$. The
theorem supplies a tree with exactly this vertex set and finite edge stabilizers. These are
trivial by torsion-freeness. For $b=0$ use a single vertex.

By Lemma~\ref{lem:separate}, specifically \eqref{eq:cocycle} and \eqref{eq:detect}, $aF\mapsto j_a$ gives the asserted set of vertices.
On restriction to $K$ their stabilizers and orbits are exactly as stated. The Bass--Serre
decomposition with trivial edge groups gives the simultaneous free factors \cite{Serre}.
\end{proof}

\section{The complement of the prescribed free factors}\label{sec:complement}

Keep $L,N,\chi,s$ as in Proposition~\ref{prop:height}. For a chain term $U=G_i\leq L$ write
$K=U\cap N$ and let $\nu$ be the restriction of $\chi$ to $U$ divided by the positive generator of
$\chi(U)$. Choose $t\in U$ of $\nu$-height one, and let $z$ act on $H_1(K;\Q)$ by conjugation by
$t$. Put
\[
                    q_U=[G:U]q,\qquad \Lambda=\Q[z,z^{-1}].
\]
Write $W_U$ for the sum in $H_1(K;\Q)$ of the homology groups of the factors displayed in
Proposition~\ref{prop:tree}. Individual conjugations in $K$ do not change this sum.

\begin{lem}\label{lem:rank}
The $\Lambda$-module $H_1(K;\Q)$ is finitely generated of rank $q_U$. Its torsion submodule has
image of dimension $\delta$ in $H_1(U;\Q)$. The submodule $W_U$ is free of rank $q_U$.
\end{lem}
\begin{proof}
Since $U''\leq[K,K]$, Proposition~\ref{prop:level} implies that $U/[K,K]$ is finitely generated.
Its kernel over $\Z$ is abelian and is generated by translates of finitely many elements. Indeed
adjoin $t$ to a finite generating set and adjust the other generators to height zero. This gives
the finite-generation assertion.

The subgroup $K\rtimes\langle t^m\rangle$ is prosolvably open in $G$ by the core argument in
Lemma~\ref{lem:chain}. The first homology of this split extension and \eqref{eq:betti} give
\[
       \dim_\Q H_1(K;\Q)/(z^m-1)H_1(K;\Q)=\delta+m q_U .
\]
A finitely generated torsion module over $\Lambda$ has bounded total rational dimension. Divide by
$m$ and let $m$ tend to infinity to find the rank $q_U$. At $m=1$ the free part contributes $q_U$,
and the coinvariants embed in $H_1(U;\Q)$. This proves the assertion about torsion.

For each $UaF\in U\backslash G/F$ set
\[
 F_a=U\cap aFa^{-1},\quad d_a'=[aFa^{-1}:F_a],\quad
                         \nu(F_a)=\ell_a\Z .
\]
Here $\ell_a>0$ by Proposition~\ref{prop:height} and finite index. Write $\ell=\ell_a$ for the
moment. The double coset splits into $\ell$ double cosets for $K$, represented by $t^j a$ for
$0\leq j<\ell$. Conjugation by $t$ permutes the corresponding homology summands cyclically. The
action of $z^\ell$ on the initial summand is induced by conjugation by an element of $F_a$ of
$\nu$-height $\ell$, since this element differs from $t^\ell$ by an element of $K$.

The group $F_a$ has free rank $1+d_a'q$ by Schreier's formula. Choose a free basis with one
element of height $\ell$ and the others of height zero, using elementary changes of basis on its
abelianization. The kernel of this height has a free basis of all translates of the height-zero
letters by powers of the first element. Its homology is therefore free of rank $d_a'q$ over
$\Q[z^\ell,z^{-\ell}]$. Taking the $\ell$ cyclically permuted summands gives a free
$\Lambda$-module of rank $d_a'q$. The indices $d_a'$ sum to $[G:U]$ by the orbits of $F$ on
$U\backslash G$, proving the lemma.
\end{proof}

At $U=L$ write the splitting as
\begin{equation}\label{eq:freeproduct}
               N=\Big(\mathop{*}_{a\in N\backslash G/F}
                         (N\cap aFa^{-1})\Big)*Y ,
\end{equation}
with representatives chosen as in Proposition~\ref{prop:tree}. The complement $Y$ has finite
rational first Betti number by Lemma~\ref{lem:rank}, since $H_1(N;\Q)/W_L$ is finitely generated
torsion. More generally, for any free factor $C$ of $Y$,
\begin{equation}\label{eq:deep}
                   b_1(C\cap U;\Q)<\infty
                     \qquad (G_i=U\leq L).
\end{equation}
Indeed, apply the Kurosh subgroup theorem to $K\leq N$ and \eqref{eq:freeproduct}, with $C$
distinguished. The intersections from the displayed factors give precisely $W_U$, since their
double cosets refine from $N$ to $K$. Thus $H_1(C\cap K;\Q)$ occurs as a separate direct summand
in $H_1(K;\Q)/W_U$.

\begin{lem}\label{lem:normalizer}
Suppose $C\leq N$ satisfies \eqref{eq:deep} and is normalized by an element of $L$ of nonzero
$\chi$-height. If $\delta=0$, then $C=1$. If $\delta=1$, then $C$ is cyclic or trivial.
\end{lem}
\begin{proof}
Suppose otherwise. Some $U=G_i\leq L$ has the property that $C\cap U$ has image of rank at least
$1+\delta$ in $U^{\ab}$. Indeed take the last chain term containing $C$. It detects an element of
$C$ in its free abelianization. If two independent images are required and the image has rank one,
the kernel on $C$ is nontrivial since $C$ is noncyclic. Take a nonidentity element of that kernel
and the last chain term containing it. It is detected there and is independent of a positive power
of the first element, as seen by mapping to the earlier abelianization. Further passage down the
chain preserves independence by taking powers.

Take a positive power $v$ of the normalizing element in $U$. It normalizes $C\cap U$. Its action
on $H_1(K;\Q)$ is $z^{\nu(v)}$, since it differs from $t^{\nu(v)}$ by an inner action of $K$. The
image of $H_1(C\cap U;\Q)$ is finite-dimensional and is preserved by this nonzero power. The
characteristic polynomial of that action places the image in the Laurent torsion.
Lemma~\ref{lem:rank} bounds its image in $H_1(U;\Q)$ by $\delta$, a contradiction.
\end{proof}

\begin{prop}\label{prop:fg}
The group $Y$ is free of finite rank, and $G$ is finitely generated.
\end{prop}
\begin{proof}
Every nontrivial subgroup has positive first Betti number by Lemma~\ref{lem:chain}. Splitting $Y$
into nontrivial free factors thus terminates after finitely many steps, since the sum of the first
Betti numbers stays fixed. If a noncyclic freely indecomposable factor $C$ occurs, its conjugacy
class in $N$ has finite orbit under conjugation by $s$. Indeed all other factors in
\eqref{eq:freeproduct} are free and can be split into cyclic factors. Kurosh puts any noncyclic
freely indecomposable subgroup in a conjugate of one of the finitely many noncyclic factors.
Applying this to an automorphism and its inverse and using malnormality gives equality for the
images of those factors. This normalizer argument is related to \cite[Lemmas~6.1--6.2]{GoelS}.

Correcting a positive power of $s$ by an element of $N$ now gives a nonzero-height normalizer of
$C$, contradicting Lemma~\ref{lem:normalizer}. So $Y$ is a finite free product of infinite cyclic
groups, possibly empty.

There are only finitely many double cosets in \eqref{eq:freeproduct}, by the positive heights in
Lemma~\ref{lem:rank}. Each displayed factor is generated by conjugating finitely many letters by
powers of a single element of $L$, using the free basis construction in that lemma. This is
unchanged by the allowed individual conjugations of the factors. Adjoin all those conjugating
elements, the finitely many letters, a basis of $Y$ and $s$. These elements generate $L$, since
they generate a subgroup containing $N$ and mapping onto $\Z$. The index $[G:L]$ is finite.
\end{proof}

\section{Recognition of the two kernels}\label{sec:recognition}

\subsection{A finite graph of free groups}
We use a finite interval of free generators, following the presentation idea in
\cite[Section~7]{GoelS}. Let $\beta$ be conjugation by $s$ on $N$ and put $\mu=[G:L]q$.

\begin{lem}\label{lem:hnn}
The group $L$ is an HNN extension of a finite-rank free group with finite-rank free edge group and
both edge images free factors. It has a finite two-dimensional classifying space of Euler
characteristic $-\mu$.
\end{lem}
\begin{proof}
Use the notation of Lemma~\ref{lem:rank} for $U=L$. For each $LaF$ choose a basis of $F_a$
consisting of $h_a$ of height $\ell=\ell_a$ and the remaining letters $b_{a,j}$ of height zero.
For the $N$-double cosets take representatives $n_i s^i a$ for $0\leq i<\ell$, with $n_i\in N$
accounting for the conjugations in \eqref{eq:freeproduct}. Suppress the dependence of $n_i$ on
$LaF$. A free basis of $N$ consists of a finite basis of $Y$ and the strings
\[
     x_{a,j,i+\ell k}=n_i s^i h_a^k b_{a,j}h_a^{-k}s^{-i}n_i^{-1},
                       \qquad k\in\Z .
\]
There are $\mu$ strings by the rank computation. The automorphism acts by
\[
    \beta(x_{a,j,n})=u_{a,i}x_{a,j,n+1}u_{a,i}^{-1}
                        \qquad(n\equiv i\bmod\ell).
\]
For $i<\ell-1$ the conjugator is $s n_i s^{-1} n_{i+1}^{-1}$, and at the last residue it is $s
n_{\ell-1}s^{\ell-1}h_a^{-1}n_0^{-1}$. These are finitely many elements of $N$.

Choose $m$ large enough that all conjugators and the $\beta$-images of the basis of $Y$ use only
that basis and letters with indices in $[-m,m]$. Let $D_0$ be free on this middle interval and the
basis of $Y$, and let $V$ also include the $\mu$ letters at $m+1$. Then
\[
       L\cong\langle V,s\mid sds^{-1}=\beta(d),\ d\in D_0\rangle .
\]
In the semidirect presentation of $L$ the relation at $n\geq m+1$ solves for the next letter, and
the relation at $n<-m$ solves for the letter at $n$ using the next one. All conjugators are
already in $D_0$. These finite recursive substitutions for each letter define an inverse to the
map from the displayed presentation to $L$.

Both $D_0$ and $\beta(D_0)$ are free factors of $N$ contained in $V$ and are free factors of $V$
by Kurosh. The graph of roses with the corresponding mapping cylinders is aspherical by the
Bass--Serre tree of contractible spaces. Its Euler characteristic is $\chi(V)-\chi(D_0)=-\mu$.
\end{proof}

\subsection{The surface case}
Suppose $\delta=1$. Each deeper $U=G_i\leq L$ has Euler characteristic $-[G:U]q$ and first Betti
number $2+[G:U]q$. Its ordinary second Betti number is one by Lemma~\ref{lem:hnn}. Thus $L$ has
integral cohomological dimension two, as does $G$ by Serre's finite-index theorem and
torsion-freeness. L\"uck approximation \cite{Luck} on the finite classifying space of $L$ gives
\[
                b_2^{(2)}(L)=\lim_i\frac{1}{[L:G_i]}=0.
\]
Indeed the residual chain has unbounded indices since $L$ is infinite. By finite-index
multiplicativity $b_2^{(2)}(G)=0$. The group $G$ is finitely generated by
Proposition~\ref{prop:fg}, residually finite solvable by construction, and has the same finite
solvable quotients as $S$. Theorem~B(2) of \cite{JM} gives $G\cong S$.

\subsection{The free case}
Suppose $\delta=0$. We first verify the acylindricity hypothesis of the finite-coefficient theorem
in \cite{GoelF}.

\begin{lem}\label{lem:acyl}
Pointwise stabilizers of sufficiently long segments of the tree of Lemma~\ref{lem:hnn} are trivial.
\end{lem}
\begin{proof}
We give the argument of \cite[Lemma~6.1]{GoelF} with the normalizer exclusion supplied here by
Lemma~\ref{lem:normalizer}. There is no nontrivial finitely generated subgroup of $N$ normalized
by an element of nonzero height. Indeed all its finite-index intersections are finitely generated,
so \eqref{eq:deep} holds.

Orient the edges by increasing height. A segment with nontrivial stabilizer is monotone. At a
reversal two different incident edges of the same type have stabilizers which are distinct
conjugates of a free factor and intersect trivially. If that factor is the entire vertex group,
only one such incident edge exists.

Fix a forward edge $e$ of stabilizer $D_0$. For each $n\geq1$ consider the $D_0$-conjugacy classes
of nontrivial stabilizers of forward segments of length $n$ starting at $e$. They form a
simultaneous free factor system in $D_0$. For $n=1$ this is immediate. For the induction, at the
terminal vertex the possible next edges are indexed by cosets of the outgoing edge image. The
transported length-$n$ systems in that image form a free factor system in the vertex group, since
the outgoing image is a free factor. Intersect all their conjugates with the incoming edge group.
Kurosh gives the length-$(n+1)$ system as simultaneous free factors, omitting trivial
intersections and counting conjugacy classes once.

These systems refine successively by truncation at the last edge. The sum of ranks cannot
increase, since factors carried by one older factor are simultaneous free factors there by Kurosh.
Once the sum stabilizes, the number of classes cannot decrease and is bounded by that sum. When
both stabilize every old class has exactly one descendant of equal rank, and inclusion of free
factors of equal finite rank is equality up to conjugacy. Hence the system stabilizes.

If the stable system is nonempty, take an arbitrarily long forward segment with stabilizer of
maximal rank in that system. Delete first edges successively while remaining in the stable range.
The pointwise stabilizer can only grow. Both stabilizers at each deletion are free factors in the
new first edge group, since the longer segment's stabilizer is also obtained by intersecting
successive edge groups starting from that edge in both directions. More explicitly, for a
subsegment its pointwise stabilizer is obtained by adjoining one edge at a time to an initial
edge. Each step intersects a subgroup of a vertex group with a free factor of that vertex group
and hence gives a free factor of the previous subgroup. Thus maximal rank forces equality at every
deletion. Transport each new first edge back to $e$. Two transported stabilizers repeat up to
$D_0$-conjugacy, since the system is finite. The two transports differ in height. Composing them
with the correcting conjugation produces a nonzero-height normalizer of a nontrivial finite-rank
subgroup of $N$, a contradiction.
\end{proof}

\begin{lem}\label{lem:surjection}
In both cases there is a continuous epimorphism
\[
                         P=\overline M\twoheadrightarrow\widehat G
\]
extending $M\to G$. If $G\cong S$ it is an isomorphism and $M\cong G$.
\end{lem}
\begin{proof}
Now that $G$ is finitely generated, its characteristic finite quotients are cofinal. Each is
preserved by $\alpha$ and extends to a finite quotient of $M\rtimes\Z$ by adjoining the cyclic
action. Thus the maps from $M$ extend compatibly to $P$. The image is dense and compact. If
$G\cong S$, the source and target are isomorphic topologically finitely generated profinite
groups, so Hopficity gives injectivity. Since $M$ embeds in $P$ by residual finiteness of the
ambient group, the original quotient $M\to G$ is injective as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kernel}]
For a surface fiber apply the surface case and Lemma~\ref{lem:surjection}. In the free case the
preimage of $\widehat L$ under that lemma is an open subgroup of the free profinite group of rank
$r$, of index $[G:L]$. It is free profinite of rank $a=1+[G:L](r-1)=1+\mu$. For every
finite-dimensional left $kL$-module $V'$ over a finite prime field, a crossed homomorphism defines
a homomorphism into a finite semidirect product, hence extends to $\widehat L$. Pullback along the
epimorphism from the free profinite group of rank $a$ gives
\[
                      \dim_k Z^1(L,V')\leq a\dim_k V'.
\]
This direction of the epimorphism supplies an upper bound without supposing that the two
completions coincide. Euler characteristic with local coefficients in the finite complex of
Lemma~\ref{lem:hnn} gives
\begin{align*}
 \dim_k H^2(L,V')&=(1-a)\dim_k V'-\dim_k H^0(L,V')+\dim_k H^1(L,V')\\
                 &=\dim_k Z^1(L,V')-a\dim_k V'\leq0 .
\end{align*}
By \cite[Theorem~B]{GoelF}, a nonfree HNN extension of a finite-rank free group with finite-rank
free edge group, both edge images free factors, and trivial pointwise stabilizers of sufficiently
long segments has some such module with nonzero second cohomology. Lemmas~\ref{lem:hnn}
and~\ref{lem:acyl} verify these hypotheses. Thus $L$ is free. The torsion-free virtually free
group $G$ is free by Serre's finite-index theorem and the Stallings--Swan theorem. Its rank is $r$
by \eqref{eq:betti}. Apply Lemma~\ref{lem:surjection} once more.
\end{proof}

\section{Recovering the peripheral curves}\label{sec:peripheral}

We return to \eqref{eq:match}. Theorem~\ref{thm:kernel} recovers a free kernel in the cusped case.
We must still prove that a positive power of its monodromy is induced by a surface homeomorphism.

\begin{prop}\label{prop:peripheral}
Let $A=F\rtimes\Z$ with $F$ a finite-rank free group and let $B=S\rtimes\Z$ be an orientable
cusped finite-volume hyperbolic three-manifold group with compact surface fiber $\Sigma$ and
$S=\pi_1\Sigma$. If an isomorphism $\widehat A\to\widehat B$ identifies the closures of the
displayed kernels, then $A$ is virtually a three-manifold group.
\end{prop}

Both kernels carry their full profinite topologies by the characteristic quotient argument of
Corollary~\ref{cor:match}. Write
$\psi:\widehat F\to\widehat S$ for the restriction. The free ranks coincide, say they are
$r\geq2$. The groups $A$ and $B$ are residually finite, by the same characteristic quotient
argument and the cyclic quotient. Pass to matched cyclic covers of equal degree so that each
boundary circle of $\Sigma$ is preserved by the geometric monodromy. Such covers match because
multiplication by a unit preserves $m\ZZ$ for every $m$. We retain the notation $A,B$. Each cusp
group of $B$ is generated by its boundary circle and a commuting height-one element.

\subsection{Periodic cyclic subgroups}
Mark the $F$-conjugacy classes of maximal cyclic subgroups of $F$ periodic under monodromy. A
generator $w$ of a marked group commutes with an element of nonzero height, after doubling a
period if needed to remove inversion. These elements generate a copy of $\Z^2$. Conversely, every
rank-two free abelian subgroup of $A$ intersects $F$ in a nontrivial cyclic subgroup whose maximal
cyclic overgroup in $F$ is marked.

Such a rank-two subgroup has closure $\ZZ^2$. The kernel of height on it is cyclic with the full
induced profinite topology by Hall's theorem in the free fiber. A lift of a generator of its
height image maps to a nonzero integer, which induces an injection on $\ZZ$. Thus the completed
map from the rank-two subgroup is injective, first on the quotient and then on the kernel.

By Wilton and Zalesskii \cite[Proposition~3.1]{WZ1}, each such closure lies in a conjugate of a
completed cusp group of $B$. These conjugates are malnormal as a family by \cite[Lemma~4.5]{WZ2}.
In particular $A$ contains neither $F_2\times\Z$ nor a Klein bottle group. Two rank-two subgroups
sharing the central factor of $F_2\times\Z$ would be in the same abelian cusp closure. In a Klein
bottle group, an element normalizing the index-two abelian subgroup must lie in the unique cusp
closure containing that subgroup, also impossible.

Intersecting a completed cusp with $\widehat S$ gives exactly the closure of its boundary cyclic,
by the height-one generating pair. Conjugation by $\widehat B$ gives no new $\widehat S$-conjugacy
classes of these cyclics, since the cusp maps onto the completed height quotient. Thus $\psi$
carries every marked cyclic closure into a conjugate in $\widehat S$ of a completed boundary cyclic.

\begin{lem}\label{lem:cyclic}
In a finite-rank free group $F$, for any generator $w$ of a maximal cyclic subgroup,
\[
                 C_{\widehat F}(w)=\overline{\langle w\rangle}.
\]
Two maximal cyclic subgroups whose closures are conjugate in $\widehat F$ are conjugate in $F$.
\end{lem}
\begin{proof}
Let $\gamma\in C_{\widehat F}(w)$ and $K\trianglelefteq F$ have finite index. Write
$\gamma=f\kappa$ with $f\in F$ and $\kappa\in\widehat K$. Then $f^{-1}wf$ and $w$ are conjugate by
$\kappa$ and both lie in $H=\langle K,w\rangle$ since $H$ is closed in the profinite topology.
Conjugacy separability of the finite-index free group $H$ gives $f\in C_F(w)H=C_F(w)K$. Intersect
over $K$.

For the second assertion write $\gamma y\gamma^{-1}=x^\lambda$ for generators of the two cyclics,
where $\lambda\in\ZZ^\times$. By Hall's theorem there is a finite-index subgroup $H$ in which $x$
belongs to a free basis. Write $\gamma=h f$ with $h\in\widehat H$ and $f\in F$. Then $fyf^{-1}\in
H$. Projection to the $x$-coordinate of the completed abelianization of $H$ shows that $\lambda$
is an ordinary integer. Thus $\lambda=\pm1$, and conjugacy separability of $H$ gives the conclusion.
\end{proof}

The completed boundary cyclic containing $\psi(w)$ lies in its centralizer.
By Lemma~\ref{lem:cyclic}, that centralizer is exactly
$\psi(\overline{\langle w\rangle})$. Thus the two cyclic closures coincide. Distinct boundary subgroups of $S$ are nonconjugate maximal
cyclic subgroups. Applying the conjugacy assertion in both free groups gives an injection of the
marked classes into the set of boundary circles. Denote the image by $J$.

\subsection{Filling the marked cyclics}
\begin{lem}\label{lem:all}
Every boundary circle belongs to $J$.
\end{lem}
\begin{proof}
Suppose otherwise. For a sufficiently large divisible integer $d$ let $F_d$ be the quotient of $F$
by the normal closure of the $d$th powers of the marked generators. Form $S_d$ using the
corresponding boundary loops. Both sets of cyclic classes are invariant under the respective
monodromies. Thus there are quotient mapping tori $A_d,B_d$. We have
\begin{equation}\label{eq:filled}
                  \widehat F_d\cong\widehat S_d,\qquad
                  \widehat A_d\cong\widehat B_d .
\end{equation}
Indeed completions of quotients are quotients by closed normal closures. Conjugacy and changing a
generator by a profinite unit preserve the closed subgroups of $d$th powers.

Since $J$ is proper, omit an unmarked boundary letter from a standard presentation of
$\pi_1\Sigma$. The marked boundary letters are part of a free basis. Hence $S_d$ is a free product
of finite cyclic groups with a finite-rank free group, and is virtually free. Each missing
boundary loop has infinite order in $S_d$. If at least two are missing, omit a different one. If
just one is missing and the genus is positive, its word maps to a nontrivial product of handle
commutators on killing all boundary generators except the omitted one. In genus zero there are at
least two marked letters from distinct factors and their product has infinite order. A missing
boundary and its commuting height-one element thus give $\Z^2$ in $B_d$ with closure $\ZZ^2$.
Indeed an infinite-order element of a virtually free group has the full cyclic topology by passage
to a finite-index free subgroup, and the finitely generated fiber carries its full topology in the
mapping torus.

On the other side the marked maximal cyclics are a malnormal quasiconvex family in the free group
$F$. The malnormal special quotient theorem \cite[Theorem~2.7 and Corollary~2.8]{AGM} implies
residual finiteness of $F_d$ by choosing $d$ divisible by the finitely many prescribed indices.
For the empty family this is automatic. By \eqref{eq:filled}, match a finite-index free subgroup
of $S_d$ to a finitely generated residually finite subgroup of $F_d$. It is free by
\cite[Theorem~A]{GoelF}, with the cyclic and trivial cases elementary. Consequently $F_d$ is
virtually free.

The group $A$ is torsion-free and free-by-cyclic and has neither of the two forbidden subgroups
above. By \cite[Theorem~11.1]{KM} it is toral relatively hyperbolic with noncyclic peripheral
groups isomorphic to $\Z^2$. Each such peripheral intersects $F$ in a maximal cyclic subgroup of
$F$. Indeed a root in $F$ normalizes a nontrivial subgroup of the peripheral and therefore belongs
to it by malnormality. These cyclics and their translates by the stable letter account for all
marks because every $\Z^2$ is parabolic.

Thus $A_d$ is exactly the peripheral filling killing the $d$th powers of these intersections.
Every peripheral quotient is virtually cyclic, and sufficiently large $d$ avoids the finite
forbidden set in Osin's filling theorem \cite[Theorem~1.1 and Corollary~1.2]{Osin}. Hence $A_d$ is
hyperbolic, also in the empty-family case. A finite-index characteristic free subgroup of $F_d$
gives a finite-index hyperbolic free-by-cyclic subgroup of $A_d$. This subgroup is virtually
compact special by Hagen and Wise \cite{HW} and Agol \cite{Agol}, with the virtually cyclic case
immediate. Its completion cannot contain $\ZZ^2$ by \cite[Theorem~D]{WZ2}. Indeed a closed abelian
subgroup there is virtually procyclic by the disjoint prime sets in that theorem. Yet its
completion must contain an open subgroup of the copy of $\ZZ^2$ in \eqref{eq:filled}, again
isomorphic to $\ZZ^2$. This contradiction proves the lemma.
\end{proof}

\subsection{Doubling and surface recognition}
Form the double $D_F$ with two vertex groups both equal to $F$, and one edge for each marked
class, using the same cyclic inclusion in the two copies. There is at least one edge by
Lemma~\ref{lem:all}. Denote the geometric double by
$D_S=\pi_1(\Sigma\cup_{\partial\Sigma}\Sigma)$. It is a closed orientable surface group of genus $r$.

\begin{lem}\label{lem:double}
The group $D_F$ is isomorphic to $D_S$.
\end{lem}
\begin{proof}
First $D_F$ is residually finite. For a nontrivial reduced graph-of-groups word take the same
finite quotient on both vertex groups, retaining the finitely many required nonmemberships in
cyclic subgroups by Hall's separability theorem. For a nonidentity vertex word retain its
nonidentity. The word survives in a finite graph of finite groups, whose fundamental group is
virtually free and residually finite.

The completions of the two doubles are isomorphic. Choose the first edge as maximal tree and by
one common inner conjugation of $\psi$ arrange that its conjugator is trivial. For each other edge
write
$\psi(w)=g c^\lambda g^{-1}$ with $c$ a boundary generator, $\lambda\in\ZZ^\times$ and
$g\in\widehat S$. Write the edge relation as $t w_1t^{-1}=w_2$. Use $\psi$ on each vertex
completion and send $t$ to $g_2t'g_1^{-1}$, with $t'$ the corresponding stable letter. The same
exponent occurs on both sides, so the relations hold. The inverse assignments use $\psi^{-1}$ and
the conjugators $\psi^{-1}(g^{-1})$. They are inverse on the stable letters as well as both vertex
groups. The maps exist by the universal property of profinite completion applied to the discrete
presentations.

For clarity, the special double here can be recognized directly by \cite[Theorem~B(1)]{JM}. Its
graph of finite roses with cyclic edge spaces gives a finite aspherical complex of dimension two,
with Euler characteristic $2-2r$. Every index-$l$ subgroup has first Betti number $2+l(2r-2)$ by
matching its completion with the corresponding finite cover of the doubled surface. Its second
Betti number is therefore one. This gives cohomological dimension two, and L\"uck approximation on
a residual normal chain gives $b_2^{(2)}(D_F)=0$. All hypotheses of that recognition theorem now hold.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:peripheral}]
We explain why the cyclic splitting of the double is geometric. Realize the group as the
fundamental group of the closed surface in Lemma~\ref{lem:double}. Map its universal cover
equivariantly to the Bass--Serre tree, transversely to edge midpoints, minimizing the number of
components of the resulting multicurve downstairs. Such maps are obtained by mapping a
triangulation equivariantly and extending over cells in the contractible tree. Inessential
components can be removed innermost first by mapping a disk and its collar to the adjacent side of
the edge. Thus all components are essential.

The dual tree of the lifted curves maps to the Bass--Serre tree, with one edge for each lifted
curve. A fold would give two adjacent lifts whose stabilizers lie in the same cyclic edge
stabilizer. Their nontrivial cyclic stabilizers are commensurable, so the lifts have the same axis
after straightening in the hyperbolic plane. They are parallel and bound a strip projecting to an
annulus. A fold allows both boundary curves to be removed by mapping this annulus and thin collars
into the star on the common outer side of the folded edge. The annular subgroup fixes the edge, so
the replacement lifts equivariantly. This contradicts minimality. The map of trees is consequently
locally injective and hence an embedding. It is onto by minimality of the Bass--Serre tree, since
every incident edge inclusion is proper.

The vertex group $F$ is therefore the fundamental group of a compact surface whose boundary
subgroups are exactly the marked classes. A positive power of the monodromy preserves each
oriented boundary conjugacy class. The Dehn--Nielsen--Baer theorem realizes its outer automorphism
by a homeomorphism. Changing the automorphism by an inner automorphism does not change the mapping
torus group. This exhibits a finite-index subgroup of $A$ as a three-manifold group.
\end{proof}

\section{The absolute comparison}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose the matched groups $A,B$ in \eqref{eq:match}. Corollary~\ref{cor:match} supplies a
primitive character of $A$ whose completed kernel is the completion of the fiber $S$ of $B$.
Theorem~\ref{thm:kernel} identifies the discrete kernel with $S$ and its full completion with that
closed subgroup. Hence $A$ is a semidirect product of the recovered kernel by $\Z$.

In the closed case the Dehn--Nielsen--Baer theorem realizes the automorphism of the surface group
up to an inner automorphism, and $A$ is a three-manifold group. In the cusped case
Proposition~\ref{prop:peripheral} makes $A$ virtually a three-manifold group. In either case $E$
is finitely generated and virtually a three-manifold group. The original group $\Gamma$ is
virtually a lattice in $\PSL$ and the original finite quotient sets agree. Xu's Corollary~1.8
\cite{Xu} therefore gives $E\cong\Gamma$.
\end{proof}


\begin{thebibliography}{99}
\raggedright
\bibitem{Agol}
I.~Agol, \emph{The virtual Haken conjecture},
\href{https://arxiv.org/abs/1204.2810}{arXiv:1204.2810}. With an appendix by I.~Agol, D.~Groves and J.~F.~Manning.

\bibitem{AGM}
I.~Agol, D.~Groves and J.~F.~Manning, \emph{An alternate proof of Wise's malnormal special
quotient theorem},
\href{https://doi.org/10.1017/fmp.2015.8}{Forum Math. Pi 4 (2016), e1}.

\bibitem{Bridson}
M.~R.~Bridson, \emph{Profinite rigidity and free groups},
\href{https://doi.org/10.1007/978-3-031-12244-6_18}{Mathematics Going Forward (2023), 233--240}.

\bibitem{BMRS}
M.~R.~Bridson, D.~B.~McReynolds, A.~W.~Reid and R.~Spitler, \emph{Absolute profinite rigidity and
hyperbolic geometry},
\href{https://annals.math.princeton.edu/2020/192-3/p01}{Ann. of Math. (2) 192 (2020), 679--719}.

\bibitem{Dicks}
W.~Dicks, \emph{An improved proof of the Almost Stability Theorem},
\href{https://arxiv.org/abs/1811.00913}{arXiv:1811.00913}.

\bibitem{Ein}
E.~Einstein, \emph{Hierarchies for relatively hyperbolic virtually special groups},
\href{https://arxiv.org/abs/1903.12284}{arXiv:1903.12284}.

\bibitem{EH}
M.~Ershov and S.~He, \emph{On finiteness properties of the Johnson filtrations},
\href{https://arxiv.org/abs/1703.04190}{arXiv:1703.04190}.

\bibitem{GoelS}
D.~Goel, \emph{Finite quotients determine every closed surface group},
\href{https://hexagonmath.org/2612.04105v2}{Hexagon preprint 2612.04105v2}.

\bibitem{GoelF}
D.~Goel, \emph{Remeslennikov's (1976) conjecture proved; finite quotients uniquely identify free
groups},
\href{https://hexagonmath.org/2612.03296v3}{Hexagon preprint 2612.03296v3}.

\bibitem{GM}
D.~Groves and J.~F.~Manning, \emph{Quasiconvexity and Dehn filling},
\href{https://arxiv.org/abs/1708.07968}{arXiv:1708.07968}.

\bibitem{HW}
M.~F.~Hagen and D.~T.~Wise, \emph{Cubulating hyperbolic free-by-cyclic groups: the general case},
\href{https://arxiv.org/abs/1406.3292}{arXiv:1406.3292}.

\bibitem{JM}
A.~Jaikin-Zapirain and I.~Morales, \emph{Prosolvable rigidity of surface groups},
\href{https://arxiv.org/abs/2312.12293}{arXiv:2312.12293}. Theorem numbering refers to version 2.

\bibitem{KM}
O.~Kharlampovich and A.~Miasnikov, \emph{Model theory and algorithms for one-relator groups},
\href{https://arxiv.org/abs/2610.25305}{arXiv:2610.25305}.

\bibitem{Kielak}
D.~Kielak, \emph{Residually finite rationally solvable groups and virtual fibring},
\href{https://arxiv.org/abs/1809.09386}{arXiv:1809.09386}.

\bibitem{Land}
M.~Landry, \emph{Stable loops and almost transverse surfaces},
\href{https://arxiv.org/abs/1903.08709}{arXiv:1903.08709}.

\bibitem{Liu}
Y.~Liu, \emph{Finite-volume hyperbolic 3-manifolds are almost determined by their finite quotient
groups},
\href{https://arxiv.org/abs/2011.09412}{arXiv:2011.09412}.

\bibitem{Liu2}
Y.~Liu, \emph{Virtual homological spectral radii for automorphisms of surfaces},
\href{https://doi.org/10.1090/jams/949}{J. Amer. Math. Soc. 33 (2020), 1167--1227}.

\bibitem{Luck}
W.~L\"uck, \emph{Approximating $L^2$-invariants by their finite-dimensional analogues},
Geom. Funct. Anal. 4 (1994), 455--481.

\bibitem{Osin}
D.~V.~Osin, \emph{Peripheral fillings of relatively hyperbolic groups},
\href{https://arxiv.org/abs/math/0510195}{arXiv:math/0510195}.

\bibitem{Reid}
A.~W.~Reid, \emph{Profinite rigidity},
\href{https://math.rice.edu/~ar99/ICM_final.pdf}{Proc. Int. Congr. Math., Rio de Janeiro (2018), 1193--1216}.

\bibitem{Serre}
J.-P.~Serre, \emph{Trees},
Springer, Berlin, 1980.

\bibitem{Sun}
H.~Sun, \emph{NonLERFness of arithmetic hyperbolic manifold groups and mixed 3-manifold groups},
\href{https://arxiv.org/abs/1608.04816}{arXiv:1608.04816}.

\bibitem{WZ2}
H.~Wilton and P.~Zalesskii, \emph{Distinguishing geometries using finite quotients},
\href{https://arxiv.org/abs/1411.5212}{arXiv:1411.5212}.

\bibitem{WZ1}
H.~Wilton and P.~Zalesskii, \emph{Profinite detection of 3-manifold decompositions},
\href{https://arxiv.org/abs/1703.03701}{arXiv:1703.03701}.

\bibitem{WiseDraft}
D.~T.~Wise, \emph{From Riches to RAAGs: 3-Manifolds, Right-Angled Artin Groups, and Cubical Geometry},
CBMS Regional Conference Series in Mathematics 117, American Mathematical Society, 2012.

\bibitem{Wise}
D.~T.~Wise, \emph{The Structure of Groups with a Quasiconvex Hierarchy},
Annals of Mathematics Studies 209, Princeton University Press, 2021.

\bibitem{Xu}
X.~Xu, \emph{Profinite rigidity in lattices of $\mathrm{PSL}(2,\C)$},
\href{https://arxiv.org/abs/2608.07350}{arXiv:2608.07350}.
\end{thebibliography}
\end{document}